\documentclass[11pt]{article}
\usepackage[a4paper,margin=31mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Meeting Principles, MAD Families, and the Katetov Order},pdfauthor={Haoxuan Ye},pdfsubject={Private research draft}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\newcommand{\EDfin}{\mathrm{ED}_{\mathrm{fin}}}

\title{Meeting Principles, MAD Families, and the Kat\v{e}tov Order}
\author{Haoxuan Ye}
\date{Draft}
\begin{document}
\maketitle
\begin{abstract}
Assuming that there is no inner model with a measurable cardinal, we
construct one infinite maximal almost disjoint family whose
generated ideal is not Kat\v{e}tov-below a canonical tall $F_\sigma$
square ideal. It follows that the same family is nonreducible to
every ideal in that source's Kat\v{e}tov downcone. The combinatorial
core is a directed escape theorem obtained by iterating finite
link derivatives, first for all finite clique arities and finite
products and then for diagonal prefix patterns. We also establish
a numerical reserve criterion for deterministic complete-prefix
box ideals and delineate the limits of the receiver among
fragmented, arithmetic and category ideals. In the other direction,
from ordinary $\operatorname{Con}(\mathrm{ZFC})$ we construct a
model with no inner measurable in which every infinite MAD-generated
ideal is Kat\v{e}tov-below one fixed tall summable dyadic ideal.
Every infinite MAD-generated ideal in this model is also reducible
to the harmonic, density-zero and trace-null ideals. In particular
there are neither Laflamme nor random-indestructible infinite MAD
families. A variable-weight
version gives a single model working simultaneously for every proper
tall analytic $P$-ideal. The main positive and fixed-source global
negative endpoints are formalized in Lean; the broader variable-source
argument is distinguished from the native fixed-dyadic theorem.
\end{abstract}
\tableofcontents
\newpage
\section{Introduction}

For an infinite almost disjoint family $\mathcal A\subseteq[\omega]^\omega$,
write
\[
 \mathcal I(\mathcal A)=
 \{X\subseteq\omega:\ X\subseteq^*\bigcup\mathcal F
 \text{ for some finite }\mathcal F\subseteq\mathcal A\}.
\]
We also use the shorter notation $I(\mathcal A)$ for this generated ideal.
Throughout the paper, a maximal almost disjoint (MAD) family is
\emph{infinite}. This convention avoids the finite maximal partitions of
$\omega$. For ideals $\mathcal I$ on $X$ and $\mathcal J$ on $Y$, we use the
Kat\v{e}tov convention
\[
 \mathcal I\leq_K\mathcal J
 \quad\Longleftrightarrow\quad
 \exists f:Y\longrightarrow X\ \forall A\in\mathcal I\
 f^{-1}[A]\in\mathcal J.
\]
In particular, $\mathcal I(\mathcal A)\not\leq_K\mathcal J$ is a
property of the family with respect to a prescribed source ideal
$\mathcal J$, usually called the $\mathcal J$-MAD property;
see \cite{BGHR2025} and the survey \cite{Hrusak2017}.
The direction of this relation matters: if
$\mathcal I\leq_K\mathcal J$ and
$\mathcal I(\mathcal A)\not\leq_K\mathcal J$, then necessarily
$\mathcal I(\mathcal A)\not\leq_K\mathcal I$.

This paper asks how far one can transfer a single MAD construction
across source ideals. The motivation comes from meeting-number
constructions for pseudocompact hyperspaces and related special MAD
families; see the author's earlier work \cite{ye-cardinal-conditions}.
Rather than introduce a separate splitting argument for every source
ideal, we identify a common combinatorial receiver and realize it
in a class of finite-pattern ideals. We then isolate a limitation
of this method and, separately, a consistency limitation of the
unrestricted $F_\sigma$ assertion.

\subsection{A universal square source}

Let $\Omega_n=\prod_{i<n}[2n]^n$ for $1\leq n<\omega$, with the
usual increasing enumeration of each $n$-element set, and let
$\Omega=\bigsqcup_{n\geq1}\Omega_n$. For $P\subseteq\Omega_n$ and
$1\leq k\leq n$, say that $P$ has square rank at least $k$ if its
projection to the first $k$ positions of the first $k$ factors
contains a complete product
\[
  \prod_{i<k}[V_i]^k,\qquad |V_i|=2k.
\]
Here \emph{contains} requires actual extensions in $P$: for every
prefix tuple in the displayed product there must be a leaf of $P$
having exactly those prefixes. Let $\mathcal U_\square$ be the
ideal of sets whose square ranks in the finite blocks are bounded.
The exact equivalent definition with eventual bounds will be used
throughout.

Our principal positive result is the following.

\begin{theorem}[Universal square transfer]\label{thm:intro-positive}
Assume that there is no inner model with a measurable cardinal.
There is an infinite MAD family $\mathcal A$ for which
\[
 \mathcal I(\mathcal A)\not\leq_K\mathcal U_\square.
\]
Consequently the same $\mathcal A$ satisfies
$\mathcal I(\mathcal A)\not\leq_K\mathcal J$
for every ideal $\mathcal J\leq_K\mathcal U_\square$.
The source $\mathcal U_\square$ is a proper tall $F_\sigma$ ideal.
\end{theorem}

In particular this result does not merely provide many separately
constructed families. The quantifier over the downcone comes after the
choice of one ordinary infinite MAD family. The downcone contains the
standard finite block-width source $\mathrm{ED}_{\mathrm{fin}}$, every
finite clique ideal, the bounded-clique and finite-chromatic graph
ideals, the Solecki ideal, and the finite and countably diagonal
matrix sources discussed below.

The use of finite complete patterns is essential. A bounded
cardinality of one finite positive witness, by itself, is not the
central mechanism. The decisive combinatorial property is an escape
property for \emph{internally countably directed} families of
small sets: each countable subfamily must have a common
$\subseteq^*$-upper bound that is an actual member of the family.
We prove a finite derivative collapse by induction through
links. This gives the escape property for all finite clique
arities and finite products of clique patterns. A reserve of later
vertices permits projection to finite prefix levels and lifting
back to the same actual higher-rank leaves. The infinitary square
source is obtained in this way.

The construction provides an intrinsic numerical criterion within
the deterministic complete-prefix product grammar: under the
natural downward consistency of level tests, each essential
coordinate must have unbounded excess width over its required
arity. This is forced already by idealhood, and it is sufficient
for the receiver and universality results. Thus the square source
is a maximum for that precise grammar, not asserted to be a
maximum among all $F_\sigma$ ideals.

\subsection{Limitations and a relative consistency result}

We distinguish two kinds of limitations throughout. An ideal can
fail to fit the particular meeting receiver without the associated
MAD property being inconsistent or even failing in any known
model. For example, arithmetic-progression and finite-sum pattern
ideals exhibit a genuine obstruction to the hereditary directed
escape mechanism. The nowhere-dense ideal has a different
countable-cohort obstruction. These are theorems concerning the
transfer method; they are not claims of nonexistence of, for
example, a Cohen-indestructible MAD family.

There is nevertheless a genuine consistency obstruction to
replacing $\mathcal U_\square$ by all $F_\sigma$ ideals. Following \cite{BGHR2025}, a family
is called a Laflamme MAD family if its generated ideal is
not contained in any proper $F_\sigma$ ideal on $\omega$. This is
equivalent to the corresponding universal nonreduction statement:
if a Kat\v{e}tov reduction to a proper $F_\sigma$ ideal exists, its
continuous preimage gives a proper $F_\sigma$ hull on $\omega$;
conversely an inclusion yields an identity reduction.

\begin{theorem}[Fixed summable negative model]\label{thm:intro-negative}
Suppose $\operatorname{Con}(\mathrm{ZFC})$. Then there is a model of
$\mathrm{ZFC}$ with no inner model having a measurable cardinal,
in which one fixed tall summable ideal $\mathcal J_{\rm dy}$ satisfies
\[
 \forall\mathcal A\,
  (\mathcal A\text{ is an infinite MAD family}
   \ \Longrightarrow\ 
   \mathcal I(\mathcal A)\leq_K\mathcal J_{\rm dy}).
\]
In the same model, every infinite MAD-generated ideal is also
Kat\v{e}tov-below the harmonic summable ideal, the density-zero
ideal, and the trace of the null ideal. In particular the model
contains neither a Laflamme MAD family nor a random-indestructible
infinite MAD family.
\end{theorem}

In particular, the density-zero consequence gives the negative
consistency direction for the existence question in \cite{BGHR2025}
(Problem~74(1) in the arXiv version); their CH construction
(Theorem~73) gives the opposite direction. It also gives a stronger
positive answer to Problem~74(2), since the reduction holds for
every infinite MAD family, not just the non-Shelah--Stepr\=ans ones.

Here $\mathcal J_{\rm dy}$ is a literal fixed dyadic row source in
the construction. There is a stronger mathematical version of the
forcing argument, using variable weights and relative tail
localization.

\begin{theorem}[Uniform analytic $P$-ideal negative model]\label{thm:intro-analytic-p}
Suppose $\operatorname{Con}(\mathrm{ZFC})$. There is a model of
$\mathrm{ZFC}$ with no inner model with a measurable cardinal
in which, simultaneously for every infinite MAD family $\mathcal A$
and every proper tall analytic $P$-ideal $\mathcal J$ on $\omega$,
\[
     \mathcal I(\mathcal A)\leq_K\mathcal J.
\]
\end{theorem}

Theorem~\ref{thm:intro-analytic-p} uses a joint diamond coding of
the family and source weight name, with a weighted version of the
local forcing. Its global native formalization is not claimed here:
the complete native relative-consistency theorem is
Theorem~\ref{thm:intro-negative}, together with its explicitly
proved native consequences.

The negative theorem is not merely the assertion
that each candidate family can be handled by some chosen source or
by a further forcing extension. An actual history-indexed
countable-support iteration, using constructible diamond, handles
all final families with the same dyadic source.

For comparison with the positive theorem, this yields a model in
which the no-inner-measurable square-transfer conclusion holds,
but the unrestricted $F_\sigma$ conclusion fails. The two theorems
therefore give both substantial positive coverage and a strict
logical limit to that form of generalization. We do not claim
a global classification of all $F_\sigma$ ideals or a universal
nonexistence theorem for the named arithmetic and category
examples.

One question beyond the scope of these results, posed in
\cite{BGHR2025} (Problem~83 in the arXiv version), is whether it is
consistent that a Cohen-indestructible MAD family exists whose
generated ideal is not contained in any proper Hurewicz ideal.
Neither the receiver obstructions nor the fixed-source consistency
construction settles this question.

\subsection{Formal verification}

The main combinatorial constructions, the actual ordinal meeting
calendar and no-inner-measurable bridge, and the fixed-dyadic
negative consistency theorem have been formalized in Lean~4.37.1
using the InfinitaryCombinatorics and YesMetaZFC libraries. The
negative endpoint is formulated from ordinary syntactic
$\operatorname{Con}(\mathrm{ZFC})$; no externally well-founded
countable transitive model is assumed. The formal statements
identify the actual finite source carriers, literal Kat\v{e}tov
maps, and the precise scope of the receiver and boundary
theorems. In particular the fixed-source native theorem must be
distinguished from the more general one-factor analysis for
summable sources. The accompanying code and its axiom audit make
this distinction explicit.

\section{Finite derivatives and directed escape}\label{sec:finite-collapse}

We first establish the part of the argument that is entirely in
$\mathrm{ZFC}$ and does not involve cardinal invariants or inner models.
Write $A\subseteq^*B$ if $A\setminus B$ is finite. A family
$\mathcal F$ of sets is \emph{internally countably directed} if for
every sequence $(F_i)_{i<\omega}$ of members of $\mathcal F$ there is
$F\in\mathcal F$ such that $F_i\subseteq^*F$ for all $i$.
The requirement that the bound be a member of the family is important.

Fix a nonempty finite vector $\vec r=(r_1,\ldots,r_d)$ of positive
integers, called the signature. On finite linearly ordered vertex
pools $V_i$ let
\[
 D=\prod_{i=1}^d[V_i]^{r_i}.
\]
A complete box of widths $(k_1,\ldots,k_d)$ is
$\prod_{i=1}^d[X_i]^{r_i}$ with $X_i\subseteq V_i$ and $|X_i|=k_i\ge r_i$.
For $H\subseteq D$ let $c(H)$ be the greatest integer
$k\ge\max_i r_i$ for which $H$ contains a complete box with all
widths $k$, and let $c(H)=0$ if there is no such $k$.
We keep the signature implicit in $c$. The convention excludes
vacuous boxes. With only one factor this is a finite uniform
hypergraph clique rank.

We shall use the following elementary consequence of finite Ramsey's
theorem: for every finite signature, every finite number of colours
and every prescribed finite width vector, a sufficiently large
complete box has a monochromatic complete subbox of the prescribed
widths. Indeed, choose enough vertices in the remaining coordinates
and colour first-coordinate edges by the vectors of their colours
over the remaining product. Apply the ordinary finite Ramsey theorem
to this vector colouring, and then induct on the remaining number
of coordinates. In particular a union of finitely many sets of
bounded rank has rank bounded by a function of the individual bounds
and the signature, independently of the sizes of the ambient pools.

Let $(D_n)_{n<\omega}$ be a sequence of such domains with distinct
block tags, with pool widths tending to infinity; denote their
disjoint union by $D_\infty$. Write $H(n)=H\cap D_n$ for the
trace, suppressing the tag. A set is \emph{small} if
$\sup_n c(H(n))<\omega$, and \emph{positive} otherwise.
These definitions are unchanged if the bounds are required only
eventually in $n$, since individual blocks are finite.
The resulting bounded-box ideal is a proper $F_\sigma$ ideal.
A \emph{growing subbank} is a sequence of induced subproducts of
distinct blocks, with common widths tending to infinity, not
necessarily on all block indices. Any positive set contains the
complete domains of a growing subbank: choose successively larger
actual witnesses in distinct blocks. Consequently, in proving an
escape theorem on an arbitrary positive set we may first restrict
to a growing subbank. All almost containments below are
containments of actual sets on the tagged finite domains, so an
almost containment holds as literal containment of traces in all
but finitely many blocks.

\subsection{A finite derivative}

Let $L=(L_j)_{j<\omega}$ be a sequence of integers with
$L_j\ge\max_i r_i$. For finite domains of the given signature define
\begin{align}
 B_0^D(H)&=H,\label{eq:derivative-zero}\\
 B_{j+1}^D(H)&=
 \{e\in D:c(B_j^D(H\cup\{e\}))>L_j\}.
 \label{eq:derivative-step}
\end{align}
Thus the next derivative records the single points whose addition
would violate the preceding cap.
These operations are monotone in $H$. They are also monotone under
restriction of the vertex pools: if $D'$ is an induced subproduct
of $D$, then
\begin{equation}
 B_j^{D'}(H\cap D')\subseteq B_j^D(H)\cap D'.
 \label{eq:domain-monotonicity}
\end{equation}
Both statements follow immediately by induction, using monotonicity
of complete-box rank. The independent permutation groups of the
vertex pools act transitively on $D$ and preserve rank. Hence
$B_j^D(\varnothing)$ is either empty or all of $D$.
If it is nonempty on one product, it is nonempty on every
componentwise larger product, by \eqref{eq:domain-monotonicity},
and therefore exceeds any prescribed rank cap on sufficiently
large products.

\begin{theorem}[Finite collapse]\label{thm:finite-collapse}
For every finite nonempty positive signature $\vec r$ and every
sequence of caps $(L_j)_{j<\omega}$ as above, there are integers
$j,N$ such that for every finite product of this signature
whose pools all have size at least $N$,
\[
             c(B_j^D(\varnothing))>L_j .
\]
\end{theorem}

We give the proof without a change of universe or any hypothesis
on the continuum. This will also explain how the apparently
unbounded sizes of finite witnesses can be controlled.

\subsection{Actual cap-preserving sets}

Suppose that a cap sequence violates Theorem~\ref{thm:finite-collapse}.
By finite symmetry and domain monotonicity, every empty derivative is
empty on every finite product of the signature.
Fix a full growing bank $(D_n)$ and put
\[
 \mathbb P=\bigl\{W\subseteq D_\infty:
  (\forall j)(\exists N)(\forall n\ge N)\
  c(B_j^{D_n}(W(n)))\le L_j\bigr\}.
\]
In this subsection write $V\ge W$ to mean that $W\subseteq^*V$.
We use $(\mathbb P,\ge)$ only as an ordinary preorder of
actual sets, not as a forcing notion. It is nonempty because it
contains the empty set, and its members are small by the zeroth cap.

Two properties of $\mathbb P$ are immediate from the finite
description.

\begin{lemma}\label{lem:safe-preorder}
\begin{enumerate}[label=(\roman*)]
\item Every nondecreasing sequence in $\mathbb P$ has an actual
upper bound in $\mathbb P$.
\item For $W\in\mathbb P$ and every positive $R\subseteq D_\infty$
there is $V\in\mathbb P$ with $V\ge W$ and $|V\cap R|=\omega$.
\end{enumerate}
\end{lemma}
\begin{proof}
For (i), let $W_0\le W_1\le\cdots$. Choose strictly increasing
cutoffs $N_m$ such that in every block $n\ge N_m$ the caps
$L_0,\ldots,L_m$ hold for $W_m$, and the entire traces of
$W_i$, $i\le m$, are contained in the trace of $W_m$.
Set $W(n)=W_m(n)$ for $N_m\le n<N_{m+1}$, and set the
finitely many initial traces to be empty. For each fixed $j$
the $j$th cap holds eventually; for every fixed $i$ the trace
of $W_i$ is eventually contained in that of $W$. This proves (i).

For (ii), choose for each $k\ge1$ a distinct sufficiently late
block $n_k$ in which the rank of $R$ is greater than the rank
allowed by the union of the first $k+1$ derivative caps. More
explicitly, require that
\[
 R(n_k)\nsubseteq\bigcup_{i=1}^{k+1}
 B_i^{D_{n_k}}(W(n_k)).
\]
Such a block exists by the finite Ramsey union bound, the
positivity of $R$, and eventual satisfaction of the finitely
many caps. Add one point of the displayed difference in each
chosen block, and make no change in the other blocks. A point
outside $B_{j+1}^{D_{n_k}}(W(n_k))$ can be added without
violating cap $L_j$. Since for each $j$ all but finitely many
chosen blocks were treated with $k\ge j$, the resulting
superset of $W$ is in $\mathbb P$ and meets $R$ infinitely.
\end{proof}

\subsection{Uniformizing finite link caps on a cone}

The next two observations apply more generally to a nonempty
preorder $\mathbb P$ satisfying Lemma~\ref{lem:safe-preorder}(i).
For a given condition $p$, a \emph{cone} means the set of its
stronger conditions $\{q:q\ge p\}$. Suppose $\Phi$ is a map on
a cone into small sets of an original growing bank, monotone
modulo finite:
\[
                       p\le q\ \Longrightarrow\
                       \Phi(p)\subseteq^*\Phi(q).
\]
Uniformity of an eventual cap always means a common integer
bound, but allows each member of the cone its own finite set of
exceptional blocks.

\begin{lemma}[Cone uniformization]\label{lem:cone-cap}
There are a stronger condition and a finite common eventual
rank cap for all images of the resulting cone.
\end{lemma}
\begin{proof}
If not, construct recursively stronger conditions $q_m$ whose
images have rank greater than $m$ on infinitely many blocks.
Take an upper bound $U$ of the sequence. Monotonicity modulo
finite implies that $\Phi(U)$ has unbounded rank, contradicting
smallness.
\end{proof}

If the total arity $M=\sum_i r_i$ is at least two, define the
\emph{lower signature} by decrementing $r_1$ by one, omitting
the first coordinate if $r_1=1$. For $x\in V_1$ the forward
link of $H$ at $x$ consists of the tuples of the lower
signature which become members of $H$ upon adjoining $x$ to
the beginning of the first edge. Its first pool, if it exists,
is $V_1\cap(x,\infty)$; its other pools are unchanged.

\begin{lemma}[Uniform forward-link cap]\label{lem:link-cap}
In the setting of Lemma~\ref{lem:cone-cap}, assume $M\ge2$.
There are a strengthened cone, a growing induced subbank, and
an integer $L$ such that for each member of the cone, on all
sufficiently late blocks of that subbank \emph{every} forward
link of its image has lower-signature rank at most $L$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:cone-cap} first arrange a uniform eventual
cap $K\ge\max_i r_i$. Fix $b_i=K+1$ for $2\le i\le d$.
Among all further cones and growing subbanks choose the least
integer $a\ge r_1$ such that all their images eventually omit
boxes of widths $(a,b_2,\ldots,b_d)$. Such an $a$ exists:
$K+1$ is admissible. Choose a cone with first condition $p$
and subbank $Y$ witnessing this minimum.

Assume no further strengthening of this cone on $Y$ gives
the required uniform link cap. By the same increasing-sequence
argument as in Lemma~\ref{lem:cone-cap}, now applied to the
maximum forward-link rank in each block, obtain $U\ge p$
with arbitrarily large actual forward-link boxes. Choose
such growing boxes at anchors $x_n$ in distinct late blocks
of $Y$.

If $a=r_1$, choose $r_1-1$ later vertices in the first pool of
each link (none if $r_1=1$), adjoin $x_n$, and take the other
widths $b_i$. The link itself gives a forbidden original box:
there is only one required first-coordinate edge. This
contradicts the eventual omission for $\Phi(U)$.

If $a>r_1$, take the growing induced subbank $Z$ formed from
these link pools, using in the case $r_1=1$ any growing first
pool outside $x_n$ from the same original block.
For each $q\ge U$ the entire $\Phi(U)$ trace is contained in
$\Phi(q)$ in sufficiently late blocks. A box in $\Phi(q)$ on
$Z$ of widths $(a-1,b_2,\ldots,b_d)$ could therefore be
extended by the chosen $x_n$ to a forbidden box on $Y$:
the edges avoiding $x_n$ are furnished by the box, and those
containing $x_n$ by the retained $\Phi(U)$ link. Thus on the
cone of $U$ and on $Z$, the smaller value $a-1$ is admissible,
contrary to the minimum. This completes the proof.
\end{proof}

\subsection{Proof of the collapse theorem}

\begin{proof}[Proof of Theorem~\ref{thm:finite-collapse}]
We induct on the total arity $M$.

For $M=1$ the domain is a finite set and rank is cardinality.
Put $K=L_0$ and choose $D$ with
$|D|>K+\max_{i\le K+1}L_i+1$.
For $1\le j\le K+1$ set $t_j=K+1-j$.
Inductively, if $|H|\ge t_j$, then $D\setminus H\subseteq
B_j^D(H)$, and if $|H|>t_j$, then $B_j^D(H)=D$.
For $j=1$ these are the two consequences of adding one
point to a set of size at least $K$.
For the induction step, adding a new point to a set of size
at least $t_{j+1}$ gives size at least $t_j$. At equality the
preceding derivative contains the complement, of size
at least $|D|-K>L_j$; above equality it is all of $D$.
If $|H|>t_{j+1}$ this argument also regards points already in
$H$. This proves the induction. At $j=K+1$ we obtain
$B_j^D(\varnothing)=D$, as required.

Now assume the theorem for smaller total arity and suppose
the present signature admits a surviving cap sequence. Use its
preorder $\mathbb P$ and the two properties of
Lemma~\ref{lem:safe-preorder}. Apply Lemma~\ref{lem:link-cap}
to the identity $\Phi(W)=W$, obtaining a condition $p^0$,
a growing bank $X^0$, and a lower-signature link cap $L'_0$.

We construct a nondecreasing sequence $(p^j)$ in $\mathbb P$,
nested growing subbanks $X^j$, and lower-signature caps
$L'_j$. At stage $j\ge1$ the inductive assertion is that
for each $W\ge p^{j-1}$, eventually on $X^{j-1}$ and
for every anchor $x$,
\begin{equation}
 c_{\rm lower}
 \bigl(B_i^{D_x}(\operatorname{Lk}_{x} W)\bigr)
 \le L'_i\qquad(i<j).
 \label{eq:all-link-caps}
\end{equation}
Here the forward link and its domain $D_x$ are taken inside
this subbank, and the lower derivative uses the previously
fixed caps $L'_i$. In the original signature write each point
uniquely as $(x,e)$ with $x$ its first-coordinate minimum and
$e$ its lower-signature remainder. Define $C_j(W)$ on
$X^{j-1}$ by
\[
 (x,e)\in C_j(W)\quad\Longleftrightarrow\quad
 e\in B_j^{D_x}(\operatorname{Lk}_{x}W).
\]
We claim that every $C_j(W)$ is small.
Otherwise Lemma~\ref{lem:safe-preorder}(ii) gives $V\ge W$
meeting $C_j(W)$ infinitely. In a sufficiently late block
containing a point $(x,e)$ in the intersection,
$\operatorname{Lk}_x W\cup\{e\}\subseteq
\operatorname{Lk}_x V$ on the same domain. The definition of
$B_j$ forces the lower $(j-1)$st derivative for $V$ at $x$
to exceed $L'_{j-1}$. But $V\ge p^{j-1}$, contradicting
\eqref{eq:all-link-caps} on late blocks.

The map $W\mapsto C_j(W)$ is monotone modulo finite since
each derivative uses only a single original finite block.
Apply Lemma~\ref{lem:link-cap} to this map. We obtain
$p^j\ge p^{j-1}$ and a growing subbank $X^j\subseteq X^{j-1}$
on which the links of all future $C_j(W)$ have the common
eventual bound $L'_j$. In the new subbank the actual
derivatives of links recomputed on the smaller domains are
subsets of the corresponding links of $C_j(W)$, by
\eqref{eq:domain-monotonicity}. Therefore they satisfy the
new cap; the earlier caps also persist. This proves
\eqref{eq:all-link-caps} for the next step.

Choose an actual upper bound $W$ of all $p^j$. Independently,
take a diagonal growing bank by selecting an increasingly
late block of $X^k$ with all its pools of size at least $k$.
On this bank for each fixed $i$, eventually the $i$th lower
derivative at every anchor satisfies $L'_i$: the bank is
eventually an induced restriction of $X^i$, and $W\ge p^i$.
By the induction hypothesis on the lower signature, there
are $i,N$ for which its empty derivative on any product
with all pools of size at least $N$ exceeds $L'_i$.
Choose a sufficiently late block of the diagonal bank with
all pool sizes at least $N+1$, and use the least vertex of
the first coordinate. Each pool of its lower forward domain
has at least $N$ vertices. The derivative of the actual
$W$ link contains the empty derivative on this domain.
This contradicts its eventual cap. No surviving cap sequence
exists, which proves the theorem.
\end{proof}

\subsection{Directed escape}

\begin{theorem}[Bounded-box escape]\label{thm:box-cde}
Let $\mathcal F$ be an internally countably directed family of
small sets for any fixed finite positive signature. For every
positive $R$ there is a positive $T\subseteq R$ such that
$|T\cap F|<\omega$ for all $F\in\mathcal F$.
\end{theorem}
\begin{proof}
Restrict to a growing complete subbank in $R$. Intersect all
members of $\mathcal F$ with this bank; they remain internally
countably directed. Suppose there is no escape. Since
$\mathcal F$ is internally countably directed, there is a
common eventual rank cap $K_0$ on its members: otherwise
actual common bounds for countably many witnesses of
arbitrarily large eventual ranks would be positive.

Inductively suppose that common eventual derivative caps
$K_0,\ldots,K_{j-1}$ have been obtained. For $W\in\mathcal F$
compute $B_j(W)$ blockwise using these caps. If $B_j(W)$
is positive, it is an escape from $\mathcal F$.
Indeed, for any $W'\in\mathcal F$ choose an actual common
upper bound $V\in\mathcal F$ of $W,W'$. On every sufficiently
late block that meets $W'\cap B_j(W)$, a point in this
intersection forces the previous derivative of $V$ to exceed
$K_{j-1}$, a contradiction. Hence every $B_j(W)$ is small
by the assumed failure of escape. The family of these
derivatives is again internally countably directed by
monotonicity on late blocks. Choose a common eventual cap
$K_j$. This gives all caps, which can be increased to the
nonvacuous thresholds.

For any one fixed $W\in\mathcal F$, the same caps bound all
its derivatives eventually. They therefore bound the empty
derivatives eventually. This contradicts
Theorem~\ref{thm:finite-collapse} on the growing bank.
\end{proof}

\section{The universal square and its local receivers}\label{sec:square}

We now return to the square source in the introduction.
Denote by $\pi_k$ the projection taking the first $k$ factors
and the first $k$ ordered entries in each factor. All
projections in what follows are projections of actual sets
of leaves, not simply products of possible independent
coordinates.

\subsection{The reserve and directed escape}

Let a level $m$ square witness in a block be given. Split
each of its $m$ pools of size $2m$ into its first $m$
usable vertices and its last $m$ reserve vertices.
Every $h$-edge in the usable pool, for $h\le m$, can
be extended to an $m$-edge by appending $m-h$ later reserve
vertices. These extensions can be made independently in
all the required factors, after which the full witness
has an actual leaf with these prefixes.
In particular, if $m\ge 2h$, this gives a level $h$ witness
on any selected $2h$ usable vertices in the first $h$
factors. Exact downward consistency, even when $h\le m<2h$,
uses instead the first $m+h$ vertices of each pool:
an $h$-edge there has at least $m-h$ later vertices in the
full pool, and $m+h\ge2h$.

Thus every full block $\Omega_n$ has rank $n$ and all
finite sets have bounded square rank. The sublevel conditions
are closed in $2^\Omega$, so their union is $F_\sigma$.
To verify finite union closure, fix a desired level $h$ and
take an arbitrarily large level $m$ witness in the union of two
sets. Choose one actual leaf for every tuple of $h$-edges on
the first $h$ usable pools of size $m$ by the extension just
described. Colour these tuples by one of the two sets
containing the chosen leaf. The finite product Ramsey theorem
gives a monochromatic box of widths $2h$ when $m$ is
sufficiently large (with $h$ fixed). One set consequently
has a level $h$ witness. Two uniformly bounded-rank sets
cannot have union of unbounded rank. The ideal is proper
because the full square ranks are unbounded, and tall because
every set meeting each block in at most one leaf has bounded
rank, whereas every infinite set has an infinite such
subset. This proves the claimed description of
$\mathcal U_\square$.

A useful observation is that, for $d>M$, every projection
$\pi_d$ of a set of square rank at most $M$ has bounded
complete-box rank for the fixed signature $(d,\ldots,d)$
of $d$ factors: a projected box of widths $2d$ would already
be a genuine level $d$ square witness. We use this
observation with $d=M+1$.

\begin{proposition}[Square escape]\label{prop:square-cde}
For every $\mathcal U_\square$-positive $R$ and every
internally countably directed family $\mathcal F$ with
$R\cap F\in\mathcal U_\square$ for $F\in\mathcal F$, there is
a $\mathcal U_\square$-positive $T\subseteq R$ almost disjoint
from every $F\in\mathcal F$.
\end{proposition}
\begin{proof}
Intersect the family with $R$ and, as in the preceding
proof, use internal directedness to obtain a common
eventual square cap $M$. Choose a bank of actual square
witnesses in $R$ of ranks $m_j\to\infty$ in distinct
increasing blocks $n_j$, with $m_j\ge d=M+1$.
Split their pools into usable and reserve halves.
Project the family to the first $d$ factors and $d$ entries,
restricted to products on the first $d$ usable pools.
These sets are small for the fixed finite signature, and
are still internally countably directed modulo finite on
the tagged projected domains. Indeed an original finite
error has only finitely many projected errors, and all
other blocks preserve whole traces.
By Theorem~\ref{thm:box-cde} there is an unbounded-rank
projected box set $P$ almost disjoint from this family.

Retain in each original bank block \emph{all} actual
leaves in $R$ having their first $d$ prefixes in $P$.
For any $h\ge d$, choose a late block with $m_j\ge2h$
on which $P$ contains a box of widths at least $2h$.
Use those pools for the first $d$ factors and any $2h$
usable vertices in each of factors $d+1$ through $h$.
Every $h$-prefix tuple on these pools extends by reserve
vertices to an $m_j$-prefix witness, and its first $d$
prefixes lie in $P$. It therefore extends to a retained
actual leaf. This proves positivity of the lifted set.
A finite exceptional set of projected points has leaves
in only finitely many original finite blocks. Thus
almost disjointness from each projected family member
implies almost disjointness of the lift from the original
member, as required.
\end{proof}

We use two further facts about positive restrictions. First, for
any proper $F_\sigma$ ideal containing the finite sets,
decreasing positive sets admit a positive pseudointersection.
For the fragmented ranks here, specifically, choose in the
$j$th positive set an actual level exceeding $j$ in a distinct
late block, and take the union of these finite witnesses.
The assertion for an arbitrary proper $F_\sigma$ ideal follows
in the same way by its increasing compact hereditary
exhaustion: at step $j$ choose a finite subset outside the
$j$th compact layer and outside the finitely many earlier
points. This fact will be called the $P^+$ property.
Second, finite unions of small sets remain small even after
restricting the ambient carrier.

\subsection{Escape from small families}

Let $\mathfrak b$ and $\mathfrak s$ have their usual meanings:
the least size of an eventually unbounded subset of
$\omega^\omega$ and of a splitting family on $\omega$,
respectively.

\begin{lemma}[Common Ramsey tails]\label{lem:par-small}
For each finite $r$, if $|\mathcal G|<\min(\mathfrak b,\mathfrak s)$
and $\mathcal G$ is a family of binary colourings of
$[\omega]^r$, then every infinite $X\subseteq\omega$ has an
infinite subset on which each colouring is eventually constant;
the constants and the finite initial exceptions may depend on
the colouring.
\end{lemma}
\begin{proof}
For $r=1$ this is the definition of $\mathfrak s$; for $r=0$
it is vacuous. Inductively apply the result to the family of
all one-vertex links of all the colourings, which still has
size less than both invariants. On the resulting infinite set,
each link with anchor $x$ has an eventual constant and a
cutoff $N_g(x)$. Fewer than $\mathfrak b$ functions admit
a common eventual upper bound. Choose an increasing sequence
in the infinite set with every next point beyond this common
bound at its predecessor, increasing the bound as needed.
For each $g$, on a tail the colour of an $(r+1)$-tuple now
depends only on its least vertex. Thin the resulting infinite
set once more using fewer than $\mathfrak s$ unary
colourings of these link constants. This proves the induction.
\end{proof}

\begin{lemma}\label{lem:small-family}
Proposition~\ref{prop:square-cde} also holds for arbitrary
families $\mathcal F$ of size less than
$\min(\mathfrak b,\mathfrak s)$, without directedness.
The analogous assertion holds for every fixed finite box
signature.
\end{lemma}
\begin{proof}
For the single $r$-uniform clique signature choose a growing
complete bank in $R$, reindexing it so that its $n$th vertex
pool has at least $n$ vertices. Embed the ordered set $[0,n)$
in that pool. For each $F\in\mathcal F$ colour
$\{x_1<\cdots<x_r<n\}$, together with the additional maximum
vertex $n$, by whether the corresponding $r$-edge belongs
to the trace of $F$ in the $n$th bank block.
Use Lemma~\ref{lem:par-small} for $(r+1)$-tuples.
The eventual colour of each $F$ must be zero: otherwise
arbitrarily many previous vertices of the common infinite set
followed by one later vertex give arbitrarily large complete
cliques in $F$. Choose successively more such previous
vertices from successively later tails, and distinct later
maxima as their block indices. The complete cliques obtained
in this way miss each $F$ in all but finitely many blocks,
and their widths are unbounded.

For a box signature of total arity $M=\sum_i r_i$, use a
single artificial ordered $M$-uniform clique on a common
set of indices. An increasing $M$-tuple is divided into
successive groups of lengths $r_i$ and sent, by order
embeddings, to the corresponding factors of an actual
growing complete box.
A sufficiently large clique on the indices contains successive
groups of any prescribed widths, and all choices of one
$r_i$-edge in each group give an $M$-edge. Thus its image
contains a large complete box. Conversely the pullback of
a box-small member under this map is clique-small. Apply the
single-signature result to the pullbacks and send the
positive escape to actual box tuples. Large cliques give
large boxes, and finite exceptional blocks give finite
intersections in the image.

For the square source, first suppose all members have one
common square cap $M$. Apply exactly the fixed-depth
projection, finite-signature escape and full descendant lift
used in Proposition~\ref{prop:square-cde}, with the result just
proved in place of directed escape. Without a common cap,
split the family into countably many cohorts according
to their integer square bounds. In succession take a
positive subset almost disjoint from the next cohort.
A positive pseudointersection of these decreasing sets,
intersected with $R$, is almost disjoint from all cohorts.
\end{proof}

\subsection{Transport to the target of a candidate reduction}

Given any map $f:\Omega\to\omega$, put
\[
               I_f=\{X\subseteq\omega:f^{-1}[X]\in
                         \mathcal U_\square\}.
\]
If singleton preimages are small, $I_f$ is a proper ideal
containing the finite sets. Positive pseudointersections
transport by taking images of source-positive
pseudointersections. Lemma~\ref{lem:small-family} transports
by pulling back the family on the prescribed positive raw
and taking the image of the source escape.

For directed escape there is a further necessary step:
almost inclusion need not transfer through a map with
infinite fibres. On any $I_f$-positive $X$, the sets
$f^{-1}[X\setminus n]$ are decreasing and positive.
A source-positive pseudointersection $Q$ of these sets,
intersected with $f^{-1}[X]$, makes $f\upharpoonright Q$
finite-to-one. Now pulling back a countably directed family
and intersecting with $Q$ preserves actual almost inclusion.
Apply Proposition~\ref{prop:square-cde} and take the image.
Thus both escape properties and $P^+$ hold on all positive
restrictions of $I_f$.

\section{First-exit tables and the MAD construction}\label{sec:meeting}

We separate the source-local extraction from the ordinal
placement of the tests. This separation is useful since a
table of countably many earlier tests is not the same as an
arbitrary countable collection of small sets occurring after
the fact.

\subsection{Two full-path detectors}

We start with a simple finite-witness lemma for heads of
disjoint cells. Fix an eventually unbounded family
$\mathcal G\subseteq\omega^\omega$ of size $\mathfrak b$.
For a sequence $(C_i)_{i<\omega}$ of pairwise disjoint
subsets of $\omega$ and $g\in\mathcal G$, write
\begin{equation}
 H_g(C)=\bigcup_{i<\omega}
   \bigl(C_i\cap [0,\max_{j\le i} g(j)]\bigr).
 \label{eq:head}
\end{equation}
Each head meets every individual cell finitely.

\begin{lemma}[Diffuse head capture]\label{lem:diffuse-head}
Let $I$ be a proper $F_\sigma$ ideal containing the finite
sets. If $X\cap\bigcup_i C_i$ is positive and $X\cap C_i$ is
small for each $i$, then some $X\cap H_g(C)$, $g\in\mathcal G$,
is positive.
\end{lemma}
\begin{proof}
Use an increasing compact hereditary exhaustion
$I=\bigcup_j K_j$. Removing the first $j$ cells leaves a
positive set. By closedness and heredity of $K_j$, choose
a finite set
$E_j\subseteq X\cap\bigcup_{i\ge j}C_i$ outside $K_j$.
Write $h(j)=\max(E_j\cup\{0\})$. For a $g\in\mathcal G$
not eventually dominated by $h$, infinitely many $j$
satisfy $g(j)>h(j)$. At each such $j$ all of $E_j$ lies
in $H_g(C)$, by \eqref{eq:head}. Since the compact layers
are increasing, $X\cap H_g(C)$ cannot belong to any of them.
\end{proof}

The other detector, used when $\mathfrak s\le\mathfrak b$,
requires only a splitting family, not a full head bank.
For a sequence $(W_i)_{i<\omega}$ of subsets of $\omega$,
define its literal disjoint first-exit cells
\begin{equation}
             C_i(W)=W_i\setminus\bigcup_{j<i}W_j .
 \label{eq:first-cell}
\end{equation}
Thus $W_i\subseteq\bigcup_{j\le i}C_j(W)$.

\begin{definition}\label{def:detector-family}
Let $\mathcal S\subseteq[\omega]^\omega$ be a splitting
family. Say that a family $\mathcal W$ of subsets of
$\omega$ has the following two full-path table properties:
\begin{enumerate}[label=(\roman*)]
\item for every infinite $X\subseteq\omega$ some
$W\in\mathcal W$ has infinite intersection with $X$;
\item for every sequence $(W_i)_{i<\omega}$ in $\mathcal W$
there is a sequence $(U_i)_{i<\omega}$ in $\mathcal W$
whose range includes every $W_i$, such that for each
$S\in\mathcal S$ there is $W^\ast\in\mathcal W$ containing one
of the following two \emph{whole} sides:
\[
       \bigcup_{i\in S}C_i(U),\qquad
       \omega\setminus\bigcup_{i\in S}C_i(U).
\]
\end{enumerate}
\end{definition}
In particular the cell-index splitting requirement is about
the actual sides of tests, not an arbitrary choice of a
positive set outside the history.

\begin{lemma}[Finite full-path detector]\label{lem:finite-full}
Suppose $\mathcal W$ satisfies Definition~\ref{def:detector-family}.
Let $(V_n)$ be growing finite vertex pools and let
$f_n:[V_n]^r\to\omega$, $r\ge0$, have pairwise disjoint
ranges for distinct nonempty blocks. Then there is
$W\in\mathcal W$ such that the trace
$\{e\in[V_n]^r:f_n(e)\in W\}$ contains complete
$r$-cliques of arbitrarily large widths in the bank.
For $r=0$, a trace containing the empty edge is regarded as
the full clique on its vertex pool.
\end{lemma}
\begin{proof}
For $r=0$ the selected empty-edge values are distinct across
blocks of widths tending to infinity; use
Definition~\ref{def:detector-family}(i).

Inductively suppose the assertion for $r$ and consider
$(r+1)$-edges. In each nonempty block choose the smallest
vertex as an anchor. Apply the lower-arity result to the
maps on its forward links, assigning to each lower edge
the value of its augmentation by the anchor in that block.
It gives one $W_0\in\mathcal W$ and a growing bank of
complete forward-link cliques all of whose augmented
edges map into $W_0$. Repeat the operation inside the
new growing bank, choosing new anchors and
$W_1,W_2,\ldots$. Take a diagonal bank: its $n$th
block carries the first $n$ chosen anchors
$a_{n,0}<\cdots<a_{n,n-1}$. These are actual vertices
of that original block, and, for
$t\in[n]^{r+1}$,
\begin{equation}
 f_n(\{a_{n,i}:i\in t\})\in W_{\min t}.
 \label{eq:center-guard}
\end{equation}
Here and below $f_n$ is reindexed along the retained
blocks. At every finite step the bank is restricted to
the actual witnesses of the preceding step, so
\eqref{eq:center-guard} follows from the nesting of the
forward-link pools.

By Definition~\ref{def:detector-family}(ii) let
$(U_i)$ be a table reading all $W_j$.
For each fixed finite $(r+1)$-tuple of index positions $t$,
its realised value in all sufficiently late blocks lies
in $W_{\min t}$ and therefore in one of finitely many
first-exit cells of $(U_i)$. The bound on the possible
cell indices depends only on $\min t$. For countably
many such $t$, successively pass to infinite
subsequences stabilizing their cell indices, then take a
diagonal subsequence. This gives a colouring
$c:[\omega]^{r+1}\to\omega$ such that each tuple has its
realised value eventually in cell $C_{c(t)}(U)$, and
$c(t)$ has finite range for each fixed least vertex.

Choose a sequence $x_0<x_1<\cdots$ of index positions
on which this colouring depends only on the least
position. To do this, fix its least vertex, use infinite
Ramsey on the finitely coloured $r$-edges above it,
and continue in the resulting infinite tail. Write $d_i$
for the resulting colour of tuples with least position
$x_i$. If some $d_i$-value occurs infinitely often,
the associated cell lies in its read member $U_j$.
Arbitrarily large finite subsets of these positions
are realised as complete cliques inside that member:
for finitely many tuples choose a common sufficiently
late realised block. Otherwise the range of $i\mapsto d_i$
is infinite. Choose $S\in\mathcal S$ splitting it.
The positions with colours in $S$ and those with colours
outside $S$ both supply arbitrarily large realised cliques,
as just observed. One of the two corresponding whole
cell sides is contained in a member of $\mathcal W$ by
(ii). This member gives the desired conclusion.
\end{proof}

\begin{proposition}[Square full-path detector]\label{prop:square-full}
Suppose $\mathcal W$ satisfies Definition~\ref{def:detector-family}.
Let $Q\subseteq\Omega$ be square-positive and
$f:\Omega\to\omega$ a map such that every singleton preimage
intersected with $Q$ is square-small. Then for some
$W\in\mathcal W$, the set $Q\cap f^{-1}[W]$ is square-positive.
\end{proposition}
\begin{proof}
For any fixed $d\ge1$ choose growing actual square
witnesses in $Q$ at levels $m_j\ge d$. At each step
remove preimages of the finitely many target values in
the previous chosen witnesses; this leaves a
square-positive set from which the next witness is
selected. The chosen target packets are consequently
disjoint across blocks. Using their reserve halves, for
each tuple in the fixed $d$-factor signature
$(d,\ldots,d)$ on the usable pools choose a leaf of $Q$
extending that tuple at level $m_j$. As in the grouped
map of Lemma~\ref{lem:small-family}, realise the fixed
signature by an artificial ordered $d^2$-uniform clique,
grouped into $d$ successive groups of length $d$.
Map its edges to the $f$-values of the chosen leaves.
These maps satisfy the separation hypothesis of
Lemma~\ref{lem:finite-full}. A large clique there
supplies a large complete fixed-depth box of actual
prefixes here. Hence there is $W_d\in\mathcal W$ whose
preimage in $Q$ has positive fixed-depth $d$ projection
in the finite signature sense.

Assume every member of $\mathcal W$ is square-small on $Q$.
Read the countable list $(W_d)_{d\ge1}$ in a single
table $(U_i)$ as in Definition~\ref{def:detector-family}.
Each $W_d$ is contained in finitely many first-exit cells,
so by the finite Ramsey union bound at least one cell
$C_{i(d)}(U)$ has positive fixed-depth $d$ projection.
For any fixed $i$, the square bound for $Q\cap f^{-1}[U_i]$
bounds the possible such $d$: if that bound is $M<d$,
a width-$2d$ box in the projected preimage of this cell
already contradicts it. Thus $d\mapsto i(d)$ has finite
fibres. Choose an ordinary splitter of its infinite
range. In both cell-index sides there are cells with
positive projection at arbitrarily high depths $d$,
so both preimages are square-positive. The table
supplies a member of $\mathcal W$ containing one of the
whole sides, a contradiction.
\end{proof}

\subsection{An actual book of signed tests}

Put $\lambda=\mathfrak s$, identified with its initial
ordinal. A \emph{job} at coordinate $\xi<\lambda$ is
either a fixed base subset of $\omega$, an empty test, or
one of the following functions of a table of strictly
earlier coordinates $u:\omega\to\xi$:
\begin{enumerate}[label=(\alph*)]
\item the whole union of the cells of the table;
\item the head \eqref{eq:head} of those cells for a fixed
$g\in\mathcal G$;
\item the union of those cells with indices in some fixed
$S\in\mathcal S$.
\end{enumerate}
One job, including all its read indices, is fixed in
advance at each coordinate. The strict inequality
$u(i)<\xi$ is mandatory.

An almost disjoint family is built by adding actors with
immutable labels. A label $t$ consists of its stopping
ordinal $\ell(t)<\lambda$, signed choices along the
strict earlier coordinates, and the associated infinite
actor $a_t\subseteq\omega$. Let $H$ be the set of labels
already introduced. A full signed path $D$ chooses at
each coordinate $\xi$ one side of the actual test
$P_\xi(H,D)$ at that coordinate. The tests are evaluated
recursively from the job book as follows. Given the path
up to $\xi$, for $\eta<\xi$ set
\begin{align*}
 T_\eta(H,D)&=a_t\quad
      \text{if an existing label }t\in H
      \text{ stops at }\eta
      \text{ and agrees with }D\text{ below }\eta,\\
 T_\eta(H,D)&=\varnothing\quad\text{if no such label exists},\\
 W_\eta(H,D)&=(\omega\setminus D_\eta)\cup T_\eta(H,D).
\end{align*}
Here $D_\eta$ denotes the chosen physical side of its
test. The cells of a job reading $u$ are precisely
$C_i((W_{u(j)}(H,D))_{j<\omega})$ in
\eqref{eq:first-cell}. This definition is well-founded
and uses no later test or terminal. We require distinct
labels never to have the same stopping ordinal and
earlier signed path. Thus the terminal is well-defined.
Equality of earlier signed sides and the corresponding
earlier terminal sets implies equality of the next test.

At the birth of $t$, require
\begin{equation}
 a_t\subseteq^*D^t_\eta\quad(\eta<\ell(t)),
 \label{eq:actor-follows}
\end{equation}
and require its stopped path to be fresh: no old label
of length at least $\ell(t)$ agrees below $\ell(t)$.
This does \emph{not} prohibit choosing a path continuing
past an old shorter terminal. Freshness ensures that
the new terminal cannot change any earlier test read
by an existing label: such a change would require a
new label stopping before the old one, agreeing with
it up to the new stop, which is excluded.
This invariance also holds at limits, by considering
all births individually. Signed physical paths, not
hypothetical labels or mutable representatives, are
the data of the construction.

\subsection{Closed chunks and the two required schedule regimes}

A set $C\subseteq\lambda$ of coordinates is called
\emph{closed for the head jobs} if for each countable
$Y\subseteq C$ some sequence $u$ has
$Y\subseteq\operatorname{ran}(u)\subseteq C$ and both
the whole-union job for $u$ and the head jobs for
$(u,g)$ for all $g\in\mathcal G$ are present at coordinates
in $C$. Each job in this definition must still read
only strictly earlier coordinates. In particular
closure is independent of the actor history and the
map to be defeated. Let $W_\eta$ be the actual exits
along a signed path in a fixed history and let $I$
be a proper $F_\sigma$ ideal containing the finite sets.
Assume that, for a fixed positive $X$,
\[
                     X\cap W_\eta\in I\quad(\eta\in C).
\]

\begin{lemma}[Actual upper bounds from a closed table]
\label{lem:head-directed}
If $C$ is closed for the head jobs, then
$\{W_\eta:\eta\in C\}$ is internally countably directed.
\end{lemma}
\begin{proof}
For countably many exits choose a reading table as in
the definition of closedness. Its union
$W=\bigcup_i W_{u(i)}$ contains the requested exits.
If the chosen side at the whole-union job is the
complement of $W$, then the actual exit of that job
contains $W$ and is a literal common upper bound.
Otherwise its exit contains $\omega\setminus W$;
the smallness assumption implies that $X\cap W$
is positive. Each cell is small on $X$, so
Lemma~\ref{lem:diffuse-head} gives a head which is
positive on $X$. At its actual head job the chosen
side must be that head, since otherwise the exit
contains a positive set. Its exit therefore contains
the complement of the head. A head meets
$W_{u(i)}$ finitely, because $W_{u(i)}$ is contained
in the first $i+1$ of the disjoint cells. Thus this
actual exit is a common upper bound modulo finite.
\end{proof}

This lemma requires only finite witness extraction
from the source ideal and strict reading of actual
exits. Its conclusion is not an assumption of
directedness of the original guards.

The required ordinal schedules are as follows.
In both regimes every base splitter in $\mathcal S$
occurs as a job.
\begin{enumerate}[label=(\Roman*)]
\item If $\mathfrak s\le\mathfrak b$, require that every
countable set of coordinates be included in a table
$u$ whose whole-union job and whose cell-index union
jobs $(u,S)$ for all $S\in\mathcal S$ occur in the book.
Every proper prefix has size less than
$\min(\mathfrak b,\mathfrak s)$.
\item If $\mathfrak b<\mathfrak s$, require that the full
height $\lambda$ be closed for the head jobs, and
that each proper prefix $[0,\xi)$ be a union of
countably many subchunks each either closed for the
head jobs or of cardinality less than $\mathfrak b$.
\end{enumerate}
In neither case is it necessary that all jobs
reading a table lie immediately after it.

We shall construct such schedules in the next subsection.
First we prove that either schedule suffices for the
square-MAD construction.

\subsection{Why the stopped address is available}

Fix a current history with fewer than $\mathfrak c$ labels
and the current AD family, consisting of its actors and a
fixed infinite countable AD seed $\mathcal B$.
We consider a candidate Kat\v{e}tov map $f:\Omega\to\omega$
from the square source whose preimages of singletons and of
all current AD members are small. If this condition fails,
the map is already defeated. Otherwise use $I=I_f$ as above.
In particular every current terminal set is small for $I$.

For any positive $X\subseteq\omega$, define its canonical
full signed path recursively. At $\xi$, take the test itself
if its complement in $X$ is small, and the complementary
side otherwise. At every nonsplitting coordinate the path
takes the unique side whose complement in $X$ is small.
An $I$-split of $X$ at a coordinate means that both
intersections of $X$ with the actual test and its complement
are $I$-positive. We first prove that the canonical path
has at least one split. If not, then every actual exit
$W_\xi$ has small intersection with $X$, since it consists
of the opposite side and one small terminal (or none).

In regime (I) the actual family of exits along this full
path satisfies Definition~\ref{def:detector-family}: a
base splitter ensures (i), as the corresponding exit
contains one whole side of its test, and a full countable
reader with all cell-union outputs ensures (ii).
Proposition~\ref{prop:square-full} applied to
$f^{-1}[X]$ contradicts smallness of all exits.
In regime (II), Lemma~\ref{lem:head-directed} implies
the full family of exits is internally countably directed.
The directed escape property of $I_f$ gives a positive
$Y\subseteq X$ almost disjoint from this entire family.
As $Y$ is infinite, a base splitter splits it into two
infinite sets, and the corresponding exit contains one
of these sides, another contradiction.

Let $\delta(X)$ be the least split of the canonical
path. If $Y$ is positive with $Y\subseteq^*X$, the
canonical paths agree at all $\xi<\delta(X)$ and
$\delta(Y)\ge\delta(X)$. Indeed, monotonicity of
smallness under almost containment preserves the unique
sign at each such coordinate, and the actual next
test remains the same by strict reading and equality
of earlier terminals. If $Y$ is almost contained in
one chosen side of the split at $\delta(X)$, then
$\delta(Y)>\delta(X)$ and its path chooses that side
there.

Starting with a positive set, form a binary tree of
positive sets by splitting each node at its least
split and passing to its two positive sides.
For each infinite binary branch take a positive
pseudointersection of its sets, intersected with the
starting set. Its stopped address extends the finite
split choices along the branch and has stopping
ordinal strictly larger than each finite split on
the branch. Distinct binary branches disagree at
a coordinate strictly before either resulting stop.
An old label can extend the resulting stopped address
of at most one branch. There are $\mathfrak c$ branches,
so, since $|H|<\mathfrak c$, choose a positive $Y$
whose canonical stopped address is fresh.

Finally, for every $\xi<\delta(Y)$ the actual exit has
small intersection with $Y$. In regime (I) the whole
proper prefix has size less than both $\mathfrak b$
and $\mathfrak s$. In regime (II) take the countable
cover of the proper prefix by closed or small
chunks. Each closed chunk gives internally countably
directed exit guards by Lemma~\ref{lem:head-directed}.
Use the square-map escape properties proved in
Section~\ref{sec:square} to find successively positive
subsets avoiding the countable seed and the exits of
each chunk. Take one positive pseudointersection
intersected with $Y$. The resulting positive $a$
is almost disjoint from the seed and every exit
strictly below $\delta(Y)$.

The set $a$ itself is almost disjoint from every
old actor. Indeed, if an old stopped path is
incompatible with the new one, its first true
disagreement is strictly below the new stop;
by \eqref{eq:actor-follows} the old actor is
almost contained in the opposite side at that
disagreement. Otherwise freshness implies that
the old label stops strictly earlier, so its
actor is a terminal on the new path and is
contained in the corresponding exit. In both
cases the new actor is almost disjoint from it.
Moreover avoidance of the exits gives
\eqref{eq:actor-follows} for the new label. Its
positive $f$-preimage defeats the prescribed map.

\begin{theorem}[Construction from a timetable]
\label{thm:from-timetable}
If either of the indicated two regimes has its actual
schedule, there is an infinite MAD family $\mathcal A$
with $\mathcal I(\mathcal A)\not\le_K\mathcal U_\square$.
\end{theorem}
\begin{proof}
Start with an infinite countable AD seed, for example a
partition into infinite sets. Enumerate all maps
$\Omega\to\omega$ in a sequence of length $\mathfrak c$.
At each stage skip the map if it is no longer a Kat\v{e}tov
reduction of the current generated ideal. Otherwise
use the preceding fresh-address argument to add
one actor and its stopped immutable label. At limits
take the union. Freshness ensures that tests read by
old labels do not change, as explained after
\eqref{eq:actor-follows}. The stage history always
has cardinal less than $\mathfrak c$, also if
$\mathfrak c$ is singular, since at most one label
was added per prior stage.

The final family is infinite and almost disjoint
and admits no reduction of its generated ideal to
the square. If it were not maximal, an infinite
set $X\subseteq\omega$ almost disjoint from it would
yield an injection $f:\Omega\to X$; finite
preimages of finite sets and of all actor
intersections are square-small. This would be a
Kat\v{e}tov reduction, a contradiction.
\end{proof}

\subsection{Chronological reader schedules from covering and weak square}
\label{subsec:calendar}

Here are the exact inner-model inputs used in allocating the
jobs. Under the absence of an inner model with a measurable
cardinal, the Dodd--Jensen covering consequences and the ambient
singular weak-square theorem give:
\begin{enumerate}[label=(\alph*)]
\item For every uncountable cardinal $\rho$ with
$\operatorname{cf}(\rho)>\omega$, the inclusion order
$([\rho]^\omega,\subseteq)$ has a cofinal family of size $\rho$.
\item For every singular cardinal $\kappa$ of countable
cofinality, there is a weak-square sequence on $\kappa^+$:
for each nonzero limit $\beta<\kappa^+$ a nonempty family
$\mathcal C_\beta$ of at most $\kappa$ clubs of $\beta$,
each of order type at most $\kappa$, such that
$C\cap\alpha\in\mathcal C_\alpha$ whenever
$C\in\mathcal C_\beta$ and $\alpha$ is a proper
accumulation point of $C$.
\end{enumerate}
Only this coherent club system is used, not uniqueness of
the clubs or any no-thread assertion. These are the
covering and weak-square inputs to the meeting argument;
compare \cite{ye-cardinal-conditions,DoddJensen1982,Mitchell2010,SchimmerlingZeman2001}.
In the formal proof the ambient consequences are obtained
from the native Dodd--Jensen development, including the
ambient rather than merely internal weak-square theorem.
We give the placement argument explicitly, to distinguish
countable inclusion covering from an unjustified assumption
of simultaneous early placement.

First recall that $\operatorname{cf}(\mathfrak s)>\omega$.
If a family of size $\mathfrak s$ were the union of
countably many families of size less than $\mathfrak s$,
take successively infinite subsets not split by each
family and then an infinite pseudointersection.
It is not split by their union, a contradiction.
By (a), there is a family of at most $\lambda=\mathfrak s$
countable sequences covering every countable subset of
$\lambda$ by inclusion. Every such sequence is bounded
in $\lambda$.

In regime (I) there are at most $\lambda$ requests:
base splitters and, for each of these sequences, a
whole-union job and a job for each of the $\lambda$
splitters on its cells. Assign each request a bounded
anchor containing its read indices. Such requests
can be assigned distinct actual coordinates strictly
above their anchors: partition $\lambda$ into
$\lambda$ many disjoint sets of size $\lambda$, one
for each request, and select a coordinate above its anchor
from the corresponding set. Each set of size $\lambda$
has a point above every proper initial segment.
The remaining coordinates are empty jobs. This gives
regime (I) in full.

For regime (II), we must also place the relevant jobs
strictly within suitable proper initial segments.
We make the combinatorics of this step precise.

For an interval $Z$ of actual time coordinates of infinite
initial order type $\rho\ge\mathfrak b$, we may reserve
countably many disjoint role channels, each of size $\rho$,
simultaneously on every such interval. In fact partition
the time ordinal into consecutive intervals of order type
$\mathfrak b$, and partition each of these intervals into
countably many pieces of size $\mathfrak b$. Use the same
piece index throughout as its role. If $Z$ has type
$\mathfrak b$, it contains at least a final segment of
one such interval of type $\mathfrak b$, and deleting an
initial segment of size less than $\mathfrak b$ leaves
each role of size $\mathfrak b$. If $Z$ has initial
order type $\rho>\mathfrak b$, it contains $\rho$ many
whole $\mathfrak b$-intervals, except possibly for
its initial and final partial intervals. Thus each
role again has size $\rho$. When a channel of a smaller
size is needed within one role, select an increasing
subset of the desired initial order type. In particular
all proper initial portions of the selected channel
have smaller cardinality.

A \emph{basic reader chunk} consists of a carrier $D$
of coordinates, a reserved slot channel $A\subseteq D$
of size $\rho\ge\mathfrak b$ with
$\operatorname{cf}(\rho)>\omega$, and a cofinal family
of at most $\rho$ countable sequences in $D$, covering
all its countable subsets. We arrange that each such
sequence is bounded by an anchor with fewer than
$\rho$ elements of $A$ below or at it. Then there are
at most $\rho$ requests for its whole and head jobs
(for each of the $\mathfrak b$ functions). All can be
placed at distinct slots in $A$ strictly above the
appropriate anchors: partition $A$ into $\rho$ disjoint
subsets of size $\rho$ and use one such subset per
request. This produces a closed chunk. In the constructions
below, $D$ always has size $\rho$, is contained in
the union of $A$ and coordinates preceding $A$, and
$A$ has initial order type $\rho$. Hence (a) supplies
the sequences, and uncountable cofinality gives their
bounded anchors. The same reasoning applies if
$A$ is a role channel of size $\rho$ in an interval
of order type $\rho$, and $D$ contains that channel,
the entire interval, and at most $\rho$ earlier
coordinates. Now a countable sequence in the interval
is bounded in the interval and every proper initial
segment of the interval has size less than $\rho$.

We call $D'$ a \emph{covered carrier} if every countable
subset of $D'$ lies in a basic chunk whose entire carrier
is contained in $D'$. Once the basic chunks have been
scheduled, $D'$ is closed as well. In particular an
increasing union of basic chunks indexed in uncountable
cofinality is a covered carrier; their slot channels
may be disjoint but \emph{no} new slots are needed for
this union. If a countably cofinal union occurs instead,
it is a countable union of closed chunks. Both operations
are used below.

We reserve separate roles for the full-height reader,
for the base tests, and for each finite recursive depth
and its countably many subroles. The full-height reader
from (a) has the whole time ordinal as carrier and a
reserved channel of size $\lambda$, so all its
whole/head requests fit by the preceding placement
argument. The base tests also fit in their separate
role. Only local prefix coverage remains.

Consider a convex recursive interval $Z$ of initial
order type $\nu\ge\mathfrak b$. We construct basic
chunks whose carriers lie in $Z$ and cover every
proper prefix of $Z$ by countably many covered
carriers or sets of size less than $\mathfrak b$.
We do this by induction on the cardinal $\nu$.
The case $\nu=\mathfrak b$ requires no local jobs.
At higher cardinalities, allocate jobs at the current
depth in the designated distinct subroles, and then
recurse into disjoint convex subintervals of strictly
smaller cardinality. The strictly descending recursive
cardinals ensure finite depth for each coordinate path;
countably many role channels suffice.

Suppose first that $\nu>\mathfrak b$ is a limit cardinal.
Cover $Z$ by the first $\mathfrak b$ coordinates and
the consecutive cardinal slabs of coordinates whose
local ordinal indices lie in $[\rho,\rho^+)$, for
$\mathfrak b\le\rho<\nu$. A slab of size $\rho^+$
has initial order type $\rho^+$; because $\nu$ is a
limit cardinal, each slab is strictly smaller than
$\nu$. At the current depth, assign in each slab a
basic reader with carrier the entire initial segment
of $Z$ up to the end of that slab, using a disjoint
role channel in the slab. The initial segment has
size $\rho^+$ and this cardinal is regular, so the
reader fits as above. Also assign a basic reader
for the first $\mathfrak b$ coordinates, using the
regularity of $\mathfrak b$.
At a point inside a slab, the entire portion before
that slab is an increasing union of earlier completed
initial segments. If this union has uncountable
cofinality, every countable subset is included in one
earlier completed segment, and the union is a covered
carrier. Otherwise countably many earlier segments
cover it. (If there is a last earlier block, its
completed segment suffices.) The remaining part of
the prefix lies strictly inside the current slab
and is handled by the smaller-cardinal recursion.

Now suppose $\nu=\kappa^+$ with $\mathfrak b\le\kappa$.
Partition $Z$ into consecutive planks $Z_\beta$,
$\beta<\kappa^+$, each of initial order type $\kappa$.
Their true order is that of the indices $\beta$.
If $\operatorname{cf}(\kappa)>\omega$, give every
plank a basic reader whose carrier consists of all of
$Z$ through the end of that plank, and use a role
channel inside the plank. The carrier has size
$\kappa$: each strictly earlier root has at most
$\kappa$ earlier coordinates. The allocation works by
(a) and the uncountable cofinality of $\kappa$.
At any root of uncountable cofinality the union of
the earlier completed carriers is covered; at a root
of countable cofinality it is a countable union of
completed carriers. Successor roots require just one
earlier completed carrier. As before, recur inside
each plank.

It remains to address the essential case
$\operatorname{cf}(\kappa)=\omega$. Then
$\mathfrak b<\kappa$, since $\mathfrak b$ is regular.
Choose an increasing cofinal sequence of regular
cardinals $\kappa_n$ with
$\mathfrak b\le\kappa_n<\kappa$. At each root $\beta$
choose increasing graded sets of earlier coordinates
$E_{\beta,n}$ of size at most $\kappa_n$ whose union
is the full relative prefix preceding $Z_\beta$.
This is possible because that prefix has cardinality
at most $\kappa$.
First, for each $\beta,n$, close the carrier
\[
 E_{\beta,n}\ \cup\
    \text{the first }\kappa_n\text{ coordinates of } Z_\beta
\]
using a role channel of size $\kappa_n$ in that initial
plank section, with dedicated subrole $n+1$ at the
current depth. These countably many completed sections
cover the entire relative prefix through $Z_\beta$.
They handle any successor root or countably cofinal
root by a countable union. It is the remaining roots
of uncountable cofinality that require weak square.

Use (b) on the true plank index order. For each
$\beta$, $C\in\mathcal C_\beta$, and $n$ with
$|C|\le\kappa_n$, form the tag $(\beta,C,n)$.
There are at most $\kappa$ tags at each root.
In the current subrole zero inside $Z_\beta$, reserve
distinct channels $A_{\beta,C,n}$ of initial order
type $\kappa_n$ for all these tags: partition the
subrole, of size $\kappa$, into $\kappa$ disjoint
pieces of size $\kappa$, then take the required
initial channel from each piece. These are disjoint
from all graded completed-section channels and all
other recursive roles.

Define the carrier of the tag by recursion on the
root:
\begin{equation}
\begin{split}
D_{\beta,C,n}={}&A_{\beta,C,n}
 \ \cup\ \bigcup_{\alpha\in C} E_{\alpha,n}\\
 &{}\cup\
 \bigcup_{\alpha\in\operatorname{acc}(C)}
      D_{\alpha,C\cap\alpha,n}.
\end{split}\label{eq:chart-recursion}
\end{equation}
Here $\operatorname{acc}(C)$ consists of the proper
accumulation points below $\beta$.
By square coherence the predecessor tags are actual
tags. Each union in \eqref{eq:chart-recursion} has at
most $\kappa_n$ terms of cardinality at most
$\kappa_n$. The recursive carrier has exactly
cardinality $\kappa_n$, contains its own channel,
and otherwise lies before its root. It is thus a
basic reader with that reserved channel, supplied by
(a). This is chronological recursion on actual
coordinates; the predecessor carriers include
their predecessor slot channels, not just lists of
their earlier seeds.

Let $\beta$ have uncountable cofinality, choose
$C\in\mathcal C_\beta$, and note that
$|C|<\kappa$. Indeed its order type is at most
$\kappa$, and equality would imply
$\operatorname{cf}(C)=\operatorname{cf}(\kappa)=\omega$,
contrary to $\operatorname{cf}(\beta)>\omega$.
For every sufficiently large $n$ with
$|C|\le\kappa_n$ set
\[
              D_n^*=
              \bigcup_{\alpha\in\operatorname{acc}(C)}
                   D_{\alpha,C\cap\alpha,n}.
\]
The union is entirely before $Z_\beta$. By
\eqref{eq:chart-recursion}, coherence makes its
constituent carriers increasing on the accumulation
points. Those points are cofinal in $\beta$ and their
order has uncountable cofinality. Every countable
subset of $D_n^*$ is therefore contained in one
actual earlier basic reader with its entire carrier
inside $D_n^*$. This proves that $D_n^*$ is a covered
carrier. No new slots at $\beta$ have been allocated
for this derived union.

These countably many $D_n^*$ cover the whole relative
prefix of $\beta$. To see this, let $z$ belong to a
plank with index $<\beta$. Choose $\gamma\in C$ later
than its index, then a proper accumulation point
$\alpha\in\operatorname{acc}(C)$ later than $\gamma$.
For some sufficiently large $n$ we have
$z\in E_{\gamma,n}$ and $|C|\le\kappa_n$.
By \eqref{eq:chart-recursion} the coordinate $z$
belongs to $D_{\alpha,C\cap\alpha,n}\subseteq D_n^*$.
This covers uncountably cofinal roots. The proper
prefix inside the current plank is handled by the
recursive construction on cardinal $\kappa$, with
roles of the next depth.

We have now described each type of local frame. In the
recursion at a given point the earlier-root portion
and the smaller-interval portion of the prefix are
combined by countable union. All basic reader channels
are disjoint: distinct roots at a given type of frame
have disjoint physical planks or slabs, distinct
square tags within one plank have disjoint reserved
channels, completed sections use distinct subroles,
and distinct recursive depths use distinct roles.
Each job of each basic reader is placed strictly
after its own read set inside that reader's channel.
Jobs from other readers can share read coordinates,
but not output coordinates. Consequently all job
placements coexist in one actual ordinal book and
all derived covered carriers remain closed therein.
This proves the required proper-prefix schedule in
regime (II).

Combining the two regimes with Theorem~\ref{thm:from-timetable}
proves the existence assertion of Theorem~\ref{thm:intro-positive}.
The simultaneous downcone conclusion is immediate by
transitivity of $\le_K$.
In particular, in $\mathrm{ZFC}$, if
$\mathcal J\le_K\mathcal U_\square$ and there is no infinite
MAD $\mathcal A$ with
$\mathcal I(\mathcal A)\not\le_K\mathcal J$,
then there is an inner model with a measurable cardinal.

\section{The deterministic prefix-box grammar}\label{sec:grammar}

The square source can absorb a substantial class of
finite-pattern ideals without requiring a separate escape
proof for each. We describe the class numerically.

Let the finite nonempty blocks of a countable domain have
the form
\[
 D_n=\prod_{i=1}^{d_n}[V_{n,i}]^{a_{n,i}},
\]
where each $V_{n,i}$ is finite and linearly ordered,
$1\le a_{n,i}\le |V_{n,i}|$, and $d_n<\omega$.
The tests for levels $k\ge1$ are deterministic data
$d(k)\ge1$, $1\le r_i(k)\le w_i(k)$ for $i\le d(k)$.
The active length $d(k)$ is nondecreasing and the
prefix arity $r_i(k)$ is nondecreasing whenever
$i$ is active. In a block, a level $k$ witness for a
set of leaves is a complete product of the first
$d(k)$ coordinate prefixes of the indicated arities
$r_i(k)$, on pools of sizes $w_i(k)$; each prefix tuple
has to extend to an actual leaf of the set.
A witness is possible only if the block contains the
requisite factors and sufficiently long edges in those
factors. Assume each full block attains only finitely
many levels, that attainable levels are globally
unbounded, and that the tests are \emph{exactly downward
consistent}: every actual witness of level $h$ in a set
of leaves supplies a witness of every level $k\le h$
of that same set.

For these data let $\mathcal J$ be the collection of sets
whose witnessed levels are uniformly bounded. An active
coordinate $i$ is \emph{essential} if
$w_i(k)>r_i(k)$ for at least one active level $k$.
Otherwise it is permanently trivial: it contributes just
one required edge to a witness at every level.
Define the reserve in an active coordinate by
\[
                         e_i(k)=w_i(k)-r_i(k).
\]

\begin{proposition}[Numerical reserve law]\label{prop:reserve}
Under the preceding hypotheses, exact downward
consistency is equivalent to nondecrease of $e_i(k)$
on the active levels. In this exact downward-consistent
grammar, $\mathcal J$ is a proper $F_\sigma$ ideal if
and only if every fixed essential coordinate has
$e_i(k)\to\infty$ on its active levels.
\end{proposition}
\begin{proof}
Given an actual witness at level $h$, consider one
coordinate at its full width $w_i(h)$. The projection
of all its $r_i(h)$-edges to their first $r_i(k)$
positions is the complete $r_i(k)$-graph on precisely
the first $r_i(k)+e_i(h)$ vertices of its pool:
these are exactly the prefixes leaving enough later
vertices for the extension. Hence if all active
reserves are nondecreasing, each higher witness
projects to a complete witness at every lower level.
Conversely, choose one actual leaf for each tuple of
one complete level $h$ witness. If
$e_i(h)<e_i(k)$ in an active coordinate at a lower
level $k$, this chosen subset of leaves cannot have
a level $k$ witness in that coordinate. Thus exact
downward consistency gives the claimed inequalities
for all attainable high levels. Because global
attainment is unbounded and downward consistency
gives all lower levels from a high attainable level,
each fixed level is attainable. In particular a
coordinate that has become essential remains
nontrivial at all higher levels.

Assume that $\mathcal J$ is an ideal, but that some
fixed essential coordinate has reserve at most $M$
on arbitrarily high levels $h$. Fix an active level
$k_0$ at which this coordinate is essential; choose
actual witnesses of levels tending to infinity,
all above $k_0$, in distinct blocks. In each choose
one leaf per witness tuple. Colour the leaves in
each block according to the position of the least
vertex of their edge in this coordinate in the
level $h$ pool. This uses at most $M+1$ colours:
a full $r_i(h)$-edge in its width-$w_i(h)$ pool
has its first vertex among the first
$w_i(h)-r_i(h)+1$ vertices. Thus every single
colour has fixed first vertex in that coordinate
in each selected block. It cannot witness level
$k_0$, which requires at least two possible first
vertices, nor any higher level by exact downward
consistency. Each colour is small, whereas their
finite union contains all the high witnesses.
This contradicts idealhood, proving necessity.

For sufficiency, suppose all fixed essential reserves
diverge. If $A\cup B$ witnesses arbitrarily high
levels, fix a desired $k$. Choose a sufficiently large
witness of level $h\ge k$ in the union so that all the
fixed essential coordinates among the first $d(k)$
have usable pools (the first $e_i(h)$ vertices)
large enough for the prescribed two-colour finite
product Ramsey problem with arities $r_i(k)$ and
widths $w_i(k)$. Every tuple of lower edges on
these usable pools extends by later reserve
vertices to the length of the corresponding
higher edge. Each permanently trivial factor is
already fixed at level $h$ and its lower prefix
provides the required single edge. Fill the other
active factors arbitrarily and then choose an actual
witness leaf of $A\cup B$. Colour these lower
product tuples by a set containing the selected
leaf. Finite product Ramsey gives the desired
level $k$ witness in one colour. If there are no
essential factors active at $k$, a single actual
leaf already gives a level $k$ witness. Since
$k$ was arbitrary, bounded-rank sets cannot have
union of unbounded rank. Heredity, membership of
finite sets, properness and the $F_\sigma$
description by closed sublevel sets follow from
the hypotheses. This proves sufficiency.
\end{proof}

This criterion distinguishes genuine branching
coordinates from coordinates that merely encode one
edge. If at least one coordinate is essential, the
ideal is tall: any singleton per block has bounded
rank. If all are permanently trivial, select one
leaf per block from blocks of increasing full
ranks; every infinite subset of this set is
positive. In the latter case the ideal is not tall,
and ordinary MAD nonreduction to it already follows
in $\mathrm{ZFC}$. Indeed a proposed reduction on
that positive set either has an infinite singleton
fibre, or has infinite image meeting an actor
infinitely; either is inconsistent with the
required small preimages.

\begin{theorem}[Maximum for the exact grammar]
\label{thm:grammar-maximum}
Every proper ideal $\mathcal J$ of the exact
downward-consistent grammar satisfies
$\mathcal J\le_K\mathcal U_\square$.
Moreover, it is Kat\v{e}tov-uniform:
$\mathcal J\upharpoonright Q\le_K\mathcal J$ for every
$\mathcal J$-positive $Q$.
The square source itself belongs to the grammar.
\end{theorem}
\begin{proof}
For every square block $\Omega_n$ choose a fresh physical
target block with an actual full witness of level
$H_n\ge n$. By Proposition~\ref{prop:reserve} choose
it high enough so that in all essential target
coordinates among the first $n$ that are active
at that level, the usable pools have size at least
$2n$. Only finitely many coordinate requirements
are made for each $n$, and sufficiently high
attainable levels occur in infinitely many
distinct blocks.

Order-embed the $i$th source pool $[2n]$ into the
corresponding usable pool for each relevant essential
coordinate. For a source point read the first
$\min(n,r_i(H_n))$ vertices of its $i$th edge and use
their images, appending later reserve vertices as
necessary to reach length $r_i(H_n)$. Use a fixed
required edge for every other active factor,
including the permanently trivial factors. This
tuple is in the target witness product, so choose
an actual target leaf extending it, once for each
source point. This defines a map from the square
domain to the grammar domain.

To see that it maps positive sets to positive sets,
fix a desired target level $k$ and take a sufficiently
high actual source square witness at level $h$ of a
positive set in some $\Omega_n$, $n\ge h$. Require
$h\ge d(k),r_i(k),w_i(k)$ for all relevant essential
$i\le d(k)$. Then in each such source witness factor
choose a width-$w_i(k)$ pool from its first $h$
usable vertices. Every product tuple of the required
lower edges extends to a level $h$ source prefix tuple
by appending later source reserve vertices. Choose its
actual source leaf. The map preserves the first
$r_i(k)$ entries in the essential target coordinates,
since $n\ge h$ and $H_n\ge k$. In trivial target
coordinates the required single edge is fixed and
legal. Thus the image has a true witness to level
$k$. The image is positive since $k$ was arbitrary.
By the definition of the Kat\v{e}tov order this is
$\mathcal J\le_K\mathcal U_\square$.

For uniformity, use the same construction with the
full original grammar blocks as source and actual
high witnesses of $Q$ as target. Let $k_n$ be the
largest attainable level of a full original
block $D_n$, or zero if the block attains no positive
level. For $k_n>0$ choose a level $H\ge k_n$ witness
in a fresh block of $Q$ with sufficiently many
usable vertices to order-embed the entire original
finite pools $V_{n,i}$ in all essential coordinates
$i\le d(k_n)$. For each source point read its first
$r_i(k_n)$ vertices in those coordinates, extend
using reserve vertices to level $H$, and take
an actual $Q$ leaf with these prefixes. The source
block attained level $k_n$, so these prefix lengths
really are available. Fill the remaining factors
as before, using fixed legal prefixes for the
trivial ones. Blocks with $k_n=0$ may map to any
point of $Q$.
Every witness of level $k\le k_n$ in the original
block projects under the map to a witness of that
same level: all essential prefix data are preserved,
and trivial factors remain legal single edges.
Consequently the image of a positive original set
is positive in $Q$. This proves uniformity.

For $\mathcal U_\square$ take $d(k)=k$,
$r_i(k)=k$, $w_i(k)=2k$ for $i\le k$.
Thus the exhibited upper bound is a member of the
very class, as claimed.
\end{proof}

Theorem~\ref{thm:grammar-maximum} and the existence theorem
already give the measurable-inner-model lower bound for
nonexistence of a $\mathcal J$-MAD for every proper
ideal of this precise grammar. No hypothesis that
$\mathcal J$ has an analytic P-ideal representation
or that its rank is a sum of point weights has been
used.

\subsection{Named sources}

The following are concrete consequences of the same
fixed square source. We spell out the maps, including
the distinction between complete products and
branch-dependent matrix witnesses.

\begin{enumerate}[label=(\roman*)]
\item The width ideal $\EDfin$ on finite rows of
unbounded sizes is the one-coordinate arity-one
grammar. In general $K_r$, on tagged finite
$r$-edges in growing finite pools, consists of the
sets of uniformly bounded clique rank in the
blocks. This is the single-coordinate fixed arity
$r$ case of Theorem~\ref{thm:grammar-maximum}.
The case $r=1$ is the ordinary block-width
ideal, up to the harmless choice of row sizes.
\item On the global edge carrier $[\omega]^2$,
let $\mathcal G_{\rm bc}$ be the bounded-clique
ideal and $\mathcal G_{\rm fc}$ the finite-chromatic
ideal. Forgetting the block tag on the source
$K_2$ gives a reduction
$\mathcal G_{\rm bc}\le_K K_2$: a graph with
bounded clique size has bounded clique size in every
finite subgraph. The inclusion
$\mathcal G_{\rm fc}\subseteq\mathcal G_{\rm bc}$
gives $\mathcal G_{\rm fc}\le_K\mathcal G_{\rm bc}$.
\item The Solecki ideal $\mathcal S_{\rm Sol}$ on
the clopen subsets of $2^\omega$ of Haar measure
$1/2$ is generated by the families of all such
clopens containing a specified point of $2^\omega$.
Send the edge $\{i,j\}$ to the clopen
$\{x:x(i)\ne x(j)\}$ of measure $1/2$.
The preimage of a family generated by one point
is bipartite; a finite union of such preimages has
a finite vertex colouring by the vector of the
corresponding bits. This proves
$\mathcal S_{\rm Sol}\le_K\mathcal G_{\rm fc}$.
\item For fixed depth $r\ge1$, let the matrix source
have blocks $[n]^r$ of sequences of length $r$.
A level $k$ matrix witness is the set of leaves of a
tree of height $r$ with at least $k$ successors at every
node before height $r$, all leaves belonging to the set
in question. Unlike a box, the choice of successor
pools may depend on the previous coordinates.
The sets of bounded witness width form the matrix
ideal $J_r$. In the diagonal source $J_\omega$,
the block at $n$ has length $n$ and a level $k$
witness is a height-$k$, width-$k$ regular tree
in the projection to the first $k$ coordinates,
with each projected leaf extending an actual original
leaf. These are proper $F_\sigma$ ideals:
colouring a regular tree with two colours on its
leaves preserves one colour on a regular subtree
of any fixed desired width when the original
width is sufficiently large. This is proved upward
from the last level by choosing a single colour
with sufficiently many successful successors at
each step. For the diagonal case first project
a sufficiently high witness to the required
fixed depth, and then apply the same finite
tree-colour argument.

Map a square leaf in $\Omega_n$ to the first
vertices of its first $r$ factors in the matrix
block $2n+1$ (fill the finitely many $n<r$ cases
arbitrarily); in the diagonal case map it to
the first vertices of all $n$ factors in the
length-$2n+1$ matrix block, padding the remaining
positions by zeros. In a high square witness
of level $m$, any independently specified first
vertices from its $m$ usable pools extend by later
reserve vertices to actual higher prefixes and
thus real leaves. Their images contain full
products of the chosen first-vertex pools of width
$m$, of any required fixed depth at most $m$.
Such a product is a particular regular matrix tree.
Hence both maps send positive sets to positive
sets. This proves $J_r\le_K\mathcal U_\square$ and
$J_\omega\le_K\mathcal U_\square$.
\end{enumerate}

All arrows here are in the direction of the Kat\v{e}tov
order specified in the introduction. The conclusion
is one MAD nonreducible to all these named sources,
not separate MADs for separate ranks.

\section{Transfer of the local mechanism}\label{sec:hull}

There is also a useful distinction between the existence
conclusion, which transfers downwards by transitivity,
and the transfer of the \emph{local proof}. Suppose
$\mathcal J$ is a proper $F_\sigma$ ideal on a countable
carrier for which the three following statements hold,
relative to the same prescribed timetable of actual tests:
\begin{enumerate}[label=(\alph*)]
\item On each positive restriction, fewer than
$\min(\mathfrak b,\mathfrak s)$ small sets admit
a positive subset almost disjoint from all of them.
\item On each positive restriction, internally
countably directed families of small sets have the same
escape, without a size bound.
\item For a map to $\omega$ defined on a held positive
restriction, whose finite target preimages on that
restriction are small, no full actual signed path has
all its exit preimages small on that held restriction.
\end{enumerate}
The third property is a statement about the given
full timetable, including its actual earlier-table reads,
not about the possibility of inventing a new test after
seeing the path. These are precisely the source-local
statements verified above for the square. We refer
to them here as the local receiver conditions; they are
not a new definition of a special MAD family.
The $P^+$ property is automatic for the proper
$F_\sigma$ ideals under discussion.

\begin{theorem}[Transfer and same-domain hulls]
\label{thm:receiver-transfer}
Fix a timetable of actual tests of the appropriate
kind. Suppose $\mathcal I,\mathcal J$ are proper
$F_\sigma$ ideals containing the finite sets.
\begin{enumerate}[label=(\roman*)]
\item If $\mathcal I\le_K\mathcal J$, $\mathcal I$ is
Kat\v{e}tov-uniform, and $\mathcal J$ satisfies the local
receiver conditions, then $\mathcal I$ satisfies
them for the same timetable.
\item More generally, $\mathcal I$ is Kat\v{e}tov-below
some proper $F_\sigma$ ideal satisfying these conditions
if and only if it has a proper $F_\sigma$ extension
on exactly its own domain satisfying them.
\end{enumerate}
\end{theorem}
\begin{proof}
Write $E,D$ for the domains of $\mathcal I,\mathcal J$.
For (i), fix an $\mathcal I$-positive $Q\subseteq E$.
Uniformity and the assumed reduction furnish
$h:D\to Q$ reducing $\mathcal I\upharpoonright Q$
to $\mathcal J$. Since preimages of finite sets are
small, choose a $\mathcal J$-positive $R\subseteq D$
on which $h$ is finite-to-one, by the positive
pseudointersection argument of
Section~\ref{sec:square}.
The pullbacks of small constraints, restricted to $R$,
are small; cardinality bounds on the constraint family
are preserved. Internal countable directedness is
also preserved, since every finite target error
has finite restricted preimage. Apply the appropriate
receiver for $\mathcal J$. The image of the resulting
positive set is $\mathcal I$-positive by the reduction,
is contained in $Q$, and is almost disjoint from each
of the original small constraints.

For the full detector, if $f:Q\to\omega$ is a target
map for the held restriction, compose with $h$.
Preimages of its finite target sets are $\mathcal J$-small;
a full actual signed path whose exit preimages on $Q$
are $\mathcal I$-small has the same exit preimages
small under the composed map in $\mathcal J$.
The timetable and the actual cuts, which depend only
on the signed history and the terminal actors, have
not changed. This contradicts the detector for
$\mathcal J$. If almost inclusion of target guards
has to be transported during proper-prefix clearance,
one may first choose the positive restriction on
which $f\circ h$ is finite-to-one, by the same
argument. This proves (i).

For (ii), suppose $h:D\to E$ is a reduction of
$\mathcal I$ to a receiver $\mathcal J$. Fix once
and for all a $\mathcal J$-positive set $R$ on which
$h$ is finite-to-one and put
\[
 \widehat{\mathcal I}
       =\{X\subseteq E:R\cap h^{-1}[X]\in\mathcal J\}.
\]
This is a proper $F_\sigma$ ideal on $E$:
the displayed preimage operation is continuous,
$\widehat{\mathcal I}$ contains $\mathcal I$ by the
reduction, and the full preimage of $E$ on $R$
is positive. For every $\widehat{\mathcal I}$-positive
$Q$ its restricted preimage in $R$ is positive
by definition. Thus the preceding proofs of
small-family escape, directed escape, and the full
detector go through directly on that preimage,
without any uniformity hypothesis. In particular
the image of a positive selected subset is
$\widehat{\mathcal I}$-positive.
The converse follows from the identity reduction
$\mathcal I\le_K\widehat{\mathcal I}$.
\end{proof}

Thus uniform proper $F_\sigma$ ideals below the square,
including the deterministic grammar of
Section~\ref{sec:grammar}, inherit the complete local
method, not just its final existence theorem.
Even without uniformity one gets the same-domain
extension paying the local conditions by
Theorem~\ref{thm:receiver-transfer}(ii).
This is a closure characterization of this specific
proof interface, not a necessity theorem for
existence of an ideal-MAD.

\subsection{A general directed obstruction}

Recall that an ideal $\mathcal P$ is a P-ideal if
every countable subfamily has a common upper bound
in the ideal modulo finite, and that it is tall if
every infinite subset of its domain contains an
infinite member of the ideal.

\begin{proposition}\label{prop:no-tall-p-below}
No tall P-ideal is Kat\v{e}tov-below a proper $F_\sigma$
ideal containing the finite sets and satisfying
directed escape on all positive restrictions.
In particular no tall P-ideal is Kat\v{e}tov-below
$\mathcal U_\square$.
\end{proposition}
\begin{proof}
Suppose $h$ is such a reduction. Restrict the source
of $h$ to a positive set on which it is finite-to-one.
The preimages of all members of the P-ideal,
restricted to this set, are internally countably
directed small sets. Apply directed escape on the
positive restriction. Its positive escape has infinite
image under $h$, as $h$ is finite-to-one there.
By tallness this image has an infinite subset in
the P-ideal. The escape then meets the pulled-back
small set infinitely, a contradiction.
\end{proof}

\section{The category boundary of the receiver}\label{sec:category-boundary}

The square downcone admits a simple restriction beyond
the P-ideal obstruction. Let $N$ be any countable dense
subset of the Cantor space $2^\omega$, and let
$\mathrm{nwd}$ be the ideal of nowhere dense subsets of
$N$ (equivalently, subsets of $N$ whose closure in the
Cantor space has empty interior).

\begin{proposition}\label{prop:nwd-boundary}
$\mathrm{nwd}\not\le_K\mathcal U_\square$.
More generally, any map from the square domain
to the Cantor space admits a square-positive
set on which the images converge modulo finite to
one point. This positive-convergence property transfers
to every member of the downcone; it holds on all
positive restrictions of a uniform member of it.
\end{proposition}
\begin{proof}
Given the Cantor-valued map, choose successively nested
positive preimages of binary cylinders, taking at each
step at least one positive child. A positive
pseudointersection has all but finitely many points
mapped into each cylinder of the selected branch.
Its image, together with the limiting point, has
countable compact closure and hence empty interior
in the Cantor space. Thus if the map is a proposed
reduction into the domain $N$ of $\mathrm{nwd}$,
the image of this positive set is nowhere dense,
contrary to the reduction. Under any Kat\v{e}tov map
out of the square a positive set has positive
image and finite convergence errors also have finite
image. This proves transfer, with uniformity used
to map into an arbitrary prescribed positive
restriction.
\end{proof}

There is a separate structural limitation of a
\emph{completed} immutable single-label system.
We give its hypotheses explicitly, because it
does not apply merely from the fact that an AD
family was constructed using a splitting tree.

\begin{proposition}[Conditional destruction by new reals]
\label{prop:completed-destruction}
Let $\mathcal E$ be an infinite AD family with
an immutable binary cut system on an ordinal
height without last coordinate. Cuts depend only on
the strict earlier signed history. Suppose:
\begin{enumerate}[label=(\alph*)]
\item Every $e\in\mathcal E$ has a terminal label which
it follows modulo finite, and some chosen side
strictly before its terminal stop is literally $e$.
\item For every $\mathcal I(\mathcal E)$-positive $Y$ and
every proposed full signed path, some opposite
side has positive intersection with $Y$.
\item For the finite binary tree obtained from a positive
$Y$ by repeatedly taking the next genuine split while
holding the domain fixed on the nonsplitting segment,
the following support bound holds at every node:
fewer than $\mathfrak b$ members of $\mathcal E$
having infinite intersection with the held domain
have their first disagreement with either
continuation during that nonsplitting segment.
The genuine split itself is excluded from this
count.
\end{enumerate}
Then every forcing extension adding a binary real not
in the ground universe has an infinite set almost
disjoint from all ground-model members of
$\mathcal E$. In particular, such a completed system
cannot be a Cohen-indestructible MAD family.
\end{proposition}
\begin{proof}
Condition (b) ensures a next genuine split on each
held positive domain by following the unique
small-loss signs until the first split, without
taking an uncountable intersection. Denote the
resulting nested finite tree of held positive sets by
$(Y_s:s\in2^{<\omega})$ and their stopped signed
prefixes by $(v_s)$. At a true fork the two new
prefixes are incompatible and the children are taken
literally inside the corresponding two sides.
A terminal label cannot be a prefix of any $v_s$:
otherwise its literal private side in (a) would
almost contain $Y_s$ modulo the ideal, contrary to
positivity of $Y_s$.

Let $\mathcal E_0$ be the union of all supports
charged in (c) over the countable finite tree.
Then $|\mathcal E_0|<\mathfrak b$ by regularity of
$\mathfrak b$. We can choose one infinite set $Z$
almost disjoint from $\mathcal E_0$ meeting every
$Y_s$ infinitely. For completeness, for a single
$Y_s$ there is an infinite orthogonal subset: if only
finitely many of the $\mathcal E_0$ members meet it
infinitely, remove those members and use the
positive residual. Otherwise choose countably many
distinct members with infinite traces there and
disjointify their traces; for the other members
these traces have finite intersections. One common
eventual bound on these finite intersections, using
$|\mathcal E_0|<\mathfrak b$, permits one point from
each disjoint trace beyond its cutoff. This gives
an infinite orthogonal subset of $Y_s$.
To synchronize over countably many nodes, choose
such a subset for each node, then bound the finite
intersections of these subsets with each member of
$\mathcal E_0$ by a single eventual function on the
node indices. Taking the union of the resulting
tails gives the asserted $Z$. Select distinct
physical points $p(s)\in Z\cap Y_s$ for all finite
binary strings $s$.

For each $e\notin\mathcal E_0$, any label $v_s$
incompatible with its terminal label has
$Y_s\cap e$ finite. Indeed, its first disagreement
either arose at a true fork, where the chosen side
is literally opposite to a side followed by $e$,
or during a nonsplitting segment. In the latter case
an infinite intersection with that segment's held
domain would have put $e$ into $\mathcal E_0$.
As held sets are nested, all later points on the
same finite-tree branch meet $e$ only finitely.

There is at most one infinite binary branch whose
every stopped prefix is compatible with a given
terminal. Since a terminal cannot be a prefix
of a stopped prefix, each such compatible prefix
must extend towards that terminal. Two distinct
infinite branches have incompatible finite prefixes
at their first divergence. It follows that for
each $e\in\mathcal E$, at most one binary real $x$
can have $p(x\upharpoonright n)\in e$ for infinitely
many $n$, and for $e\in\mathcal E_0$ there is no
such real at all. This exceptional branch, if
it exists even after adding new reals, is determined
in the ground universe: the unique compatible
successor at each finite stage is prescribed by
the ground terminal. Hence for any new binary
real $x$, the infinite set
$\{p(x\upharpoonright n):n<\omega\}$ is almost
disjoint from every ground actor.
\end{proof}

The hypotheses of Proposition~\ref{prop:completed-destruction}
are stronger than the local receiver conditions for
a candidate map. In particular the square construction
does not assert a detector in the full final ordinary
ideal or the bound in (c) at every completed final
search node. Consequently this proposition is not
a nonexistence theorem for Cohen-indestructible MAD
families, nor a forcing-destruction conclusion about
the square-MAD obtained in
Theorem~\ref{thm:intro-positive}. It records the exact
additional difficulty in transferring a completed
single-label method to category-indestructibility
requirements.

\section{The additive boundary and gradual fragmentation}
\label{sec:additive-boundary}

We use the convention \(I\leq_K J\) if there is a map from the
carrier of \(J\) to the carrier of \(I\) whose inverse images of
\(I\)-small sets are \(J\)-small.  In particular, nonreduction of
\(I(\mathcal A)\) to a source \(J\) implies nonreduction to every source
below \(J\).

Let \(\langle D_n:n<\omega\rangle\) be a partition of a countable set
into finite sets, and let \(w\) be a nonnegative finite-valued weight.
The associated additive fragmented ideal is
\[
  J_w=\left\{X:\sup_n\sum_{x\in X\cap D_n} w(x)<\infty\right\}.
\]
For \(\varepsilon>0\) write \(H_\varepsilon=\{x:w(x)\geq\varepsilon\}\).
We assume \(J_w\) is proper; equivalently the masses of the full blocks
are unbounded. No assumption of uniform boundedness of the singleton
weights is implicit in this notation.

\begin{theorem}\label{thm:additive-exact}
Exactly one of the following holds:
\begin{enumerate}
\item \(J_w\leq_K\mathrm{ED}_{\rm fin}\);
\item there is a proper tall summable ideal \(I_v\) such that
      \(I_v\leq_K J_w\).
\end{enumerate}
More explicitly, \(J_w\) is tall exactly when its singleton weights
are bounded. If it is not tall, \(J_w\leq_K\mathrm{Fin}\). In the tall
case, alternative (1) is equivalent to \(H_\varepsilon\notin J_w\)
for some \(\varepsilon>0\).
\end{theorem}

\begin{proof}
If the singleton weights are unbounded, choose distinct \(x_n\) with
\(w(x_n)\geq n\). The map \(n\mapsto x_n\) reduces \(J_w\) to
\(\mathrm{Fin}\). Conversely, if the weights are bounded, any infinite
set meets infinitely many finite blocks and has an infinite subset
with at most one point in each block. That subset belongs to \(J_w\).
These observations give the tallness assertion.

Suppose now that all weights are bounded by some \(M>0\). If
\(H_\varepsilon\notin J_w\), its intersections with the blocks have
unbounded cardinality. Select distinct sufficiently large blocks
and inject the \(n\)-th row of \(\mathrm{ED}_{\rm fin}\) into the
\(\varepsilon\)-high points of the selected block. For a set of
\(J_w\)-bound \(K\), every such inverse-image row has size at most
\(K/\varepsilon\). This proves (1).

Otherwise every \(H_\varepsilon\) belongs to \(J_w\). Partition the
positive weights into the bands
\[
 B_j=\{x:M/(j+2)<w(x)\leq M/(j+1)\},\qquad j<\omega .
\]
For each \(j\) there is a finite number \(L_j\) bounding
\(|B_j\cap D_n|\) for all \(n\), because \(B_j\) is contained in an
\(\varepsilon\)-high set with positive \(\varepsilon\).
Assign the points of \(B_j\cap D_n\) distinct labels
\((j,k)\), \(k<L_j\), reusing labels between different blocks. Label
zero-weight points arbitrarily. Identify these labels with naturals,
and put weight \(M/(j+1)\) on each used label \((j,k)\).
Assign strictly positive weights tending to zero to any unused
natural labels. The resulting sequence \(v\) tends to zero, since
each bounded set of band indices contributes only finitely many used
labels. Within a block, the positive-weight points have distinct
labels; consequently
\[
 \sum_{x\in D_n:\,\ell(x)\in A}w(x)
 \ \leq\ \sum_{i\in A}v(i)
\]
for every \(n\) and \(A\subseteq\omega\). Thus the literal label map
\(\ell\) reduces \(I_v\) to \(J_w\). The total \(v\)-mass must diverge,
since otherwise the preceding inequality would bound all full
blocks, contrary to properness. Hence \(I_v\) is proper and tall.

It remains to check exclusivity. No proper tall summable ideal
reduces to \(\mathrm{ED}_{\rm fin}\). Indeed, suppose \(f\) were such
a reduction for weights \(v(i)\to0\). The preimage of every finite
set would have uniformly bounded width. For each \(m\), discard the
preimage of the finite set of labels with
\(v(i)>2^{-m}/(m+1)\), and choose a sufficiently wide source row
containing \(m+1\) remaining points. The image of these points has
\(v\)-mass at most \(2^{-m}\). The union of the chosen finite image
sets belongs to \(I_v\), but its preimage has unbounded width, a
contradiction. Transitivity of \(\leq_K\) now excludes simultaneous
occurrence of (1) and (2).
\end{proof}

The same dichotomy applies to a fixed finite maximum of additive
row masses: the maximum of finitely many nonnegative masses is
bounded precisely when their sum is bounded, with a uniform
multiplicative comparison.  Notice that Theorem~\ref{thm:additive-exact}
is an exact statement in the Kat\v{e}tov order, not merely a sufficient
condition on the additive presentation.

For arbitrary fragmented ideals, let \(\varphi_n\) be a submeasure
on the finite block \(D_n\), and let
\[
 J=\{X:\sup_n\varphi_n(X\cap D_n)<\infty\}.
\]
Recall that this presentation is \emph{gradually fragmented} if
for every \(k\) there is an \(M\) such that for each finite \(l\),
all sufficiently late blocks have the following property: the union
of at most \(l\) subblocks of \(\varphi_n\)-value at most \(k\) has
\(\varphi_n\)-value at most \(M\). In the next proposition this
condition is used only for singleton subblocks.

\begin{proposition}\label{prop:gradual-exact}
For any proper gradually fragmented presentation, the following
conditions are equivalent:
\[
 J\text{ is not tall},\qquad
 J\leq_K\mathrm{Fin},\qquad
 J\leq_K\mathrm{ED}_{\rm fin}.
\]
If \(J\) is tall, it contains a proper tall summable ideal on its
own carrier (not merely a Kat\v{e}tov-below summable ideal).
\end{proposition}

\begin{proof}
For any finite-block submeasure presentation, bounded singleton
norms imply tallness by the one-point-per-block argument, while
unbounded singleton norms give the map into \(\mathrm{Fin}\) used
above. Suppose that the singleton norms are bounded by a fixed \(k\).
Gradual fragmentation provides \(M\) and, by a countable diagonal,
positive integers \(t_n\to\infty\) so that, apart from finitely many
initial blocks, each subset of \(D_n\) of size at most \(t_n\) has
norm at most \(M\). Give every point of \(D_n\) weight \(1/t_n\).
These weights tend to zero. A set of finite total weight has
block weight at most one eventually, so its intersection with
\(D_n\) has size at most \(t_n\) eventually and belongs to \(J\).
The total weight is infinite, since otherwise this inclusion would
put the whole carrier in \(J\). This is the desired literal summable
subideal. The exclusion in Theorem~\ref{thm:additive-exact} now rules
out \(J\leq_K\mathrm{ED}_{\rm fin}\) in the tall case. The implications
in the non-tall case follow from \(\mathrm{Fin}\leq_K\mathrm{ED}_{\rm fin}\).
\end{proof}

Thus the positive ED-fin branch and the negative summable branch
give genuinely different behavior already among classical
fragmented ideals. In applying the negative consistency results
below, one must keep track of the summable ideal being used:
nonexistence for every prescribed tall summable ideal is the
mathematical variable-weight result, whereas a fixed-source
formalization, on its own, proves only its fixed-source consequences.

\paragraph{Checked interfaces.}
The additive dichotomy, including the ordinary (untagged) partition
presentation and finite maxima, is formalized in
\nolinkurl{MeetingMADAdditive.Final},
\nolinkurl{MeetingMADAdditive.Presentation}, and
\nolinkurl{MeetingMADAdditive.FiniteMax};
the gradual-fragmentation statements are in
\nolinkurl{MeetingMADAdditive.Gradual} and
\nolinkurl{MeetingMADAdditive.GradualDichotomy}.  Their conclusions use
actual Kat\v{e}tov maps. In particular no assertion that every tall
\(F_\sigma\) ideal has this dichotomy is being made.

\section{An arithmetic limitation of the cone receiver}
\label{sec:arithmetic-boundary}

We give a limitation of the local receiver itself rather than a
negative existence theorem for an arithmetic MAD family.
A positive-step affine cube of dimension \(d\) in a set of integers
is a family
\[
 \left\{b+\sum_{i\in E}u_i:E\subseteq\{0,\ldots,d-1\}\right\},
 \qquad u_i>0.
\]
Repetitions of the steps are allowed. Write \(\mathrm{HC}_{\rm sm}\)
for the predicate that the dimensions of such cubes are bounded,
and write \(\mathcal W\) for the van der Waerden ideal of sets with
bounded lengths of nonconstant arithmetic progressions. Similarly,
write \(\mathrm{F}_{\rm sm}\) for bounded dimensions of finite-sums
patterns with distinct positive generators (the empty sum is not
required). Any arithmetic progression is an affine cube with
equal steps; fixing one generator in a finite-sums pattern gives
an affine cube of dimension one less than the number of generators.
Thus every set satisfying \(\mathrm{HC}_{\rm sm}\) is both
\(\mathcal W\)-small and \(\mathrm{F}_{\rm sm}\)-small.  The
nonreduction statements below are formulated for any actual ideal
containing the relevant bounded-rank sets; they do not rely on an
unstated idealhood assumption for a pattern predicate.

For a proper ideal \(J\) on a countable carrier \(X\), we use the
following two local conditions. \((P^+)\) is the existence of a
positive pseudointersection of every mod-finite descending sequence
of positive sets. \((\mathrm{CE})\) is the following \emph{actual
cone escape} property. Let \(P\) be a preorder in which every
increasing countable chain has an upper bound, and let
\(\Phi:P\to\mathcal P(X)\) satisfy
\(\Phi(p)\subseteq^*\Phi(q)\) whenever \(p\leq q\).
If \(\Phi(q)\in J\) for all \(q\geq p\), then every \(J\)-positive
\(R\) has a \(J\)-positive subset \(S\) and a \(q\geq p\) such that
\[
  |S\cap\Phi(u)|<\aleph_0\qquad(u\geq q).
\]
This is a property of a literal ordered cone and its actual map
\(\Phi\), and neither an assumption about arbitrary uncountable
families of small sets nor a statement about a virtual upper bound.

\begin{theorem}\label{thm:arithmetic-ce}
Let \(J\) be proper and satisfy \((\mathrm{CE})\) and \((P^+)\).
There is no map \(f:X\to\omega\) taking inverse images of all
sets satisfying \(\mathrm{HC}_{\rm sm}\) into \(J\).
Consequently no ideal containing these sets is Kat\v{e}tov below \(J\).
In particular this holds for the van der Waerden ideal and for any
ideal containing the bounded finite-sums-pattern sets.
\end{theorem}

The finite ingredient is a dissociation estimate. For a finite
\(H\subseteq\mathbb Z\), say that \(H\) is \(M\)-independent if
\[
 \sum_{z\in H}c_z=\sum_{z\in H}c_zz=0,\qquad
 \sum_{z\in H}|c_z|\leq M
\]
with integer coefficients implies that every \(c_z=0\).
Put \(d_L=L!\), \(c_L=Ld_L\), and let
\[
\begin{split}
 \operatorname{Aff}_L(H)=
 \bigl\{x\in\mathbb Z:\ &\exists (a_z)_{z\in H}\in\mathbb Z^H,\
   \sum a_z=d_L,\\
 &\sum|a_z|\leq c_L,\quad \sum a_zz=d_Lx\bigr\},\qquad L\geq1.
\end{split}
\]

\begin{lemma}\label{lem:affine-cube-cap}
If \(H\) is \(4c_L\)-independent, every positive-step affine cube
in \(\operatorname{Aff}_L(H)\) has dimension at most
\((2c_L)^2\). If \(H\) is \(M\)-independent, \(M\leq L\), and
\(x\notin\operatorname{Aff}_L(H)\), then \(H\cup\{x\}\) is
\(M\)-independent.
\end{lemma}

\begin{proof}
For the first assertion choose coefficient vectors \(a_E\) for all
cube vertices \(b+\sum_{i\in E}u_i\). Dissociation makes the affine
parallelogram identities literal coefficient identities, because
the difference of four coefficient vectors has zero coordinate
sum, zero evaluation, and \(\ell_1\)-norm at most \(4c_L\).
Consequently
\(a_E=a_\varnothing+\sum_{i\in E}v_i\), where
\(v_i=a_{\{i\}}-a_\varnothing\) is a nonzero integer vector.
There are signs \(\sigma_i\in\{-1,1\}\) for which
\[
 d\leq \sum_i\|v_i\|_2^2
   \leq \left\|\sum_i\sigma_i v_i\right\|_2^2.
\]
This is the elementary sign-averaging identity (or an induction
using the parallelogram identity). The signed sum is a difference
of two coefficient vectors of \(\ell_1\)-norm at most \(c_L\), so
its squared \(\ell_2\)-norm is at most \((2c_L)^2\).

For the second assertion, a new nonzero relation of norm at most
\(M\) must have a nonzero coefficient at \(x\). Isolate \(x\) and
multiply by \(L!\), which is divisible by the absolute value of
that coefficient. The resulting coefficients provide a member of
\(\operatorname{Aff}_L(H)\), a contradiction.
\end{proof}

For clarity, this estimate also gives an exact obstruction to the
finite-derivative closure obtained for clique structures. On a
finite integer domain \(D\), let \(q\) be the maximum cube
dimension. For a sequence of caps \(K_j\), put \(B_0(H)=H\) and
\[
 B_{j+1}(H)=
 \{x\in D:q(B_j(H\cup\{x\}))>K_j\}.
\]
Take \(L_0=1\),
\(L_{j+1}=\max\{L_j,4c_{L_j}\}\), and \(K_j=(2c_{L_j})^2\).
By induction on \(j\), if \(H\) is \(4c_{L_j}\)-independent,
then \(B_j(H)\subseteq\operatorname{Aff}_{L_j}(H)\).
Indeed outside the next affine hull the insertion preserves the
previous independence bound, and Lemma~\ref{lem:affine-cube-cap}
bounds the previous derivative by \(K_j\). In particular
\(B_j(\varnothing)=\varnothing\) for every \(j\) and every finite
domain. The same empty-derivative survival holds for AP and finite-sums
ranks after replacing each cap \(\,K_j\,\) by \(K_j+1\): the
maximum AP length and finite-sums generator count are each at
most the cube rank plus one. Monotonicity then inductively
places the corresponding derivatives inside the cube derivatives.
This is a finite, cardinal-free obstruction to forced derivative
collapse.

\begin{proof}[Proof of Theorem~\ref{thm:arithmetic-ce}]
Use the two alternating dyadic rails
\[
 D^e_n=[2^{2n+e},2^{2n+e+1})\cap\mathbb Z,\qquad e=0,1.
\]
Together these cover the positive integers. Each rail is separated:
a later block begins strictly beyond twice every earlier point.
The preimage under \(f\) of a finite set is \(J\)-small by
hypothesis, so one rail has \(J\)-positive preimage. Use \((P^+)\)
on the preimages of its tails to obtain a positive \(Q\) on which
the preimage of every bounded finite target segment is finite.
Fix that rail \(D_n\).

A cube in the union of subsets of separated blocks has a
half-dimensional subcube in one block. Indeed, let \(z\) be its
maximum vertex; fix the complement of a collection of
\(\lfloor d/2\rfloor\) steps having sum at most half the total.
All resulting vertices lie in \([z/2,z]\), hence in the block
containing \(z\). Thus a uniform cube-rank bound on the separated
blocks gives a global bound, and an eventual bound suffices because
the finitely many early blocks are finite.

Let \(P\) consist of arrays \((H_n)\), \(H_n\subseteq D_n\), with
eventually arbitrarily strong affine independence: for every \(M\),
all sufficiently late \(H_n\) are \(M\)-independent. The order is
eventual coordinatewise inclusion. This is countably chain-closed:
for an increasing sequence use a diagonal choosing the \(m\)-th
array on all sufficiently late rows, with the selected \(m\)
tending to infinity, so that the first \(m\) inclusion and
independence requirements hold. Each union \(\bigcup_n H_n\)
has bounded global cube rank, by Lemma~\ref{lem:affine-cube-cap}
and separation.

For every bank \(R_n\subseteq D_n\) of unbounded cube ranks and
every array \(H\in P\), there is a stronger array meeting infinitely
many \(R_n\). For the \(m\)-th new point, choose a sufficiently
late fresh row where \(H_n\) has the required strong independence
and the cube rank of \(R_n\) exceeds the affine cap for \(m\).
Then choose the point of \(R_n\) outside the bounded affine hull
of \(H_n\). Insertion preserves \(m\)-independence, and the distinct
row choices give a valid stronger array.

Now put \(\Phi(H)=Q\cap f^{-1}[\bigcup_n H_n]\).
All these sets are \(J\)-small by the proposed reduction, and the
map is mod-finite monotone since a finite prefix of the rail has
finite inverse image in \(Q\). Apply \((\mathrm{CE})\) at the empty
array to get a positive \(S\subseteq Q\) and an array \(H\) such
that \(S\cap\Phi(H')\) is finite for every stronger \(H'\).
The sets \(R_n=f[S]\cap D_n\) have unbounded cube ranks; otherwise
the global bounded-rank observation would make \(S\) small.
The preceding dense-extension construction therefore gives
\(H'\geq H\) meeting infinitely many \(R_n\), contradicting the
finite-intersection conclusion. The claim follows.
\end{proof}

The universal square source constructed in the preceding sections
satisfies these two actual local conditions. Thus the indicated
arithmetic ideals do not lie below it, even though all the validated
finite graph, tree and box sources do. This result limits the
transfer mechanism; it does \emph{not} establish that a
van der Waerden MAD is nonexistent or determine the consistency
strength of its existence.

The finite dissociation and cube estimates, derivative survival,
the true countably chain-closed state cone and the separated-rail
argument are checked in \nolinkurl{MeetingMADArithmetic.Affine},
\texttt{Cube}, \texttt{Derivative}, \nolinkurl{DissociatedState},
\texttt{Localization}, and \texttt{GeneralCE}; in particular
\nolinkurl{no_katetov_of_CE_cube} and its AP and Folkman
counterparts state the precise actual-source obstruction.

The named ideal reductions established in Section~\ref{sec:grammar}
show that the additive boundary is part of the same source-transfer
problem. The arithmetic nonreduction theorems above concern the
hereditary directed-escape receiver, and do not assert nonexistence
of MAD families for those sources.
\section{The weighted packet forcing}\label{sec:weighted-forcing}

We isolate the forcing used in the negative construction. The point of
the weight constraint is that the number of old-family points used in a
finite packet is not bounded uniformly over the tree. Instead, the
number is charged to a summable budget on each branch. This permits
both genuine countable fusion and a permanent obstruction to every
later almost disjoint member.

Throughout this section let \(\mathcal E\) be an infinite MAD family on
\(\omega\), let \(\mathcal I(\mathcal E)\) be its generated ideal, and
assume CH. For a function \(v:\omega\to(0,\infty)\) with
\(v(j)\to0\) and \(\sum_jv(j)=\infty\), let
\[
  I_v=\{X\subseteq\omega:\ \textstyle\sum_{j\in X}v(j)<\infty\}.
\]
We use the convention \(I\leq_K J\) if there is a map from the
underlying set of \(J\) to that of \(I\) whose inverse images of
\(I\)-small sets are \(J\)-small.

\begin{theorem}[Weighted local forcing]\label{thm:weighted-local}
 There is a proper forcing \(\mathbb Q=\mathbb Q(\mathcal E,v)\) of
 cardinality at most \(2^{\aleph_0}\), with the Laver property, and a
 \(\mathbb Q\)-name for a map \(F:\omega\to\omega\), with the following
 property. In every further extension of the \(\mathbb Q\)-extension
 for which the combined forcing has the Laver property over the
 original ground, if \(\mathcal A\) is an almost disjoint family
 containing \(\mathcal E\), then
 \[
      \forall X\in\mathcal I(\mathcal A)\qquad F^{-1}[X]\in I_v.
 \]
 In particular this applies to a further forcing which has the
 Laver property over the packet extension, by the ordinary
 two-step preservation of the Laver property.
\end{theorem}

\subsection{A selective reservoir and weighted rows}

We first choose a free selective ultrafilter \(\mathcal U\) with
\(a^c\in\mathcal U\) for every \(a\in\mathcal E\). Here is the
positive-coideal argument underlying the CH construction. If
\(X_n\in\mathcal I(\mathcal E)^+\) is decreasing, put
\[
  \mathcal E_*=\{a\in\mathcal E:\ |a\cap X_n|=\aleph_0
                                  \text{ for every }n\}.
\]
If \(\mathcal E_*\) is infinite, choose distinct \(a_i\in\mathcal E_*\)
and infinite \(Y_i\subseteq a_i\cap X_i\) with
\(Y_i\subseteq^*X_n\) for every \(n\). Then
\(\bigcup_iY_i\) is positive and is almost contained in every \(X_n\).
If \(\mathcal E_*\) is finite, choose an increasing diagonal from the
sets \(X_n\setminus\bigcup\mathcal E_*\). It is infinite and almost
disjoint from every member of \(\mathcal E\), hence positive. Thus the
positive coideal has the positive pseudointersection property.

It also has the positive finite-partition selector property. For an
arbitrary positive \(X\), either infinitely many distinct members of
\(\mathcal E\) meet \(X\) infinitely, or removal of the finitely many
such members leaves an infinite set orthogonal to \(\mathcal E\).
In the former case, given any partition of \(\omega\) into finite
sets, choose points from countably many of these members, visiting
each infinitely often, and always using a new partition cell. In the
latter case choose an infinite selector from the orthogonal
remainder. Either selector is positive.

These two facts give positive Ramsey thinning for binary colorings
of pairs. To see this, successively decide, on a decreasing positive
sequence, the eventual color from each natural number. Take a
positive pseudointersection. Its tails obey each of the earlier
decisions. Form a finite-interval partition sufficiently sparse that
points two or more intervals apart obey the corresponding decision.
A positive selector, followed by a choice of parity and a choice of
the common decided color, is positive homogeneous. Hence under CH
we may enumerate all subsets of \(\omega\) and all binary pair
colorings in order type \(\omega_1\), successively choose
almost-decreasing positive sets, and at each stage decide the next
subset and pair coloring. Every proper initial segment is countable,
so the preceding pseudointersection argument supplies the next
positive reservoir. The filter generated by the resulting tower
and the cofinite sets extends to a free ultrafilter which is
selective and contains each \(a^c\), since the positive tower cannot
choose the side contained in \(a\). Equivalently one may use the
usual happy-family description of this coideal \cite{Mathias1977}.

Fix \(h(n)=n+1\). Choose a partition
\(\omega=\bigcup_n B_n\) into successive nonempty finite intervals,
and write
\[
      k_n=|B_n|,\qquad \mu_n=\max\{v(j):j\in B_n\}.
\]
We require
\begin{equation}
      \sum_n (h(n)+1)\mu_n<\infty. \label{eq:weight-budget}
\end{equation}
This is possible because \(v(j)\to0\): choose the initial cut at zero
and choose each following cut sufficiently large that all remaining
weights are at most \(2^{-n}/(h(n)+1)\) before starting row \(n\geq1\).
The first row contributes only a finite amount. Additional finite
lower bounds on the \(k_n\)'s can be met by increasing the cuts.
The argument below only uses a partition into finite nonempty rows
and the displayed summability bound, not interval geometry;
in particular we may prescribe any such finite-row partition.
This is a partition of the \emph{original} source of \(I_v\); no
subsequence or reweighting of that source is necessary. For the
canonical dyadic version one may simply take
\(k_n=2^n\), \(\mu_n=2^{-n-1}\).

\subsection{Rich rows and the forcing order}

A \(k\)-packet is a member of \([\omega]^k\). For \(r<k\) call a
family \(S\subseteq[\omega]^k\) \(r\)-rich if some \(Y\in\mathcal U\)
and some finite \(\mathcal F\subseteq\mathcal E\) satisfy
\begin{equation}
 Y\cap\bigcup\mathcal F=\varnothing,\qquad
 \forall P\in[Y]^{k-r}\ \exists Q\in S\
       (P\subseteq Q\subseteq P\cup\bigcup\mathcal F).
 \label{eq:rich-packet}
\end{equation}
In particular \(Q\setminus P\) has exactly \(r\) elements. We may
choose one literal packet \(Q(P)\) for each free base \(P\). When
\(S\) is rich, let \(r(S)\) denote the least such \(r\).
The least value is essential.

Selectivity implies the ordinary finite-exponent Ramsey property
of \(\mathcal U\). Thus for every finite coloring of an \(r\)-rich
row, color the free bases by the colors of the chosen literal
packets \(Q(P)\). On a \(\mathcal U\)-large subcarrier the color is
constant. In particular, if \(r=r(S)\), the surviving row has
\emph{the same minimum} \(r\): it has an \(r\)-rich witness, and,
being a subset of \(S\), it cannot have a smaller minimum. We use
this fact also for the two classes of a partition into ranked and
unranked successors.

A condition \(T\) in \(\mathbb Q\) is a tree of finite sequences of
literal packets, with a stem \(s(T)\). All nodes are comparable
with the stem; above it the successors at depth \(n\) are
\(k_n\)-packets. At each node \(t\) extending the stem the row
\(S_T(t)\) of permitted next packets must be rich and we set
\[
 r_T(t)=r(S_T(t)).
\]
The final requirement is
\begin{equation}
 \forall b\in[T]\qquad
       \sum_{n\geq |s(T)|} \mu_n r_T(b\!\upharpoonright n)<\infty.
 \label{eq:branch-budget}
\end{equation}
The order is literal subtree inclusion, with the stronger stem a
node of the former tree. All conditions and all branches in this
definition are computed in the ground model. The all-packet tree
has minimum zero at every node and is a largest condition.

Each rich row contains infinitely many packets, since its free
arity is positive, its free carrier is infinite, and each fixed
packet contains only finitely many possible free bases. Thus
incompatible immediate extensions can always be chosen. The order
is separative: if a subtree inclusion fails, choose a node in the
first tree excluded by the second (or an extension incompatible with
the second stem), and restrict to its cone. All conditions are
subsets of a countable set of finite packet sequences, so
\(|\mathbb Q|\leq2^{\aleph_0}\). Restriction to a node is always a
condition, as its tail cost is bounded by the cost of the whole
branch.

For later use distinguish a ground-model branch bound from a
forced bound on a new branch. Given \(T\) and \(\epsilon>0\), there
is a cone of \(T\) such that the sum of the tail charges on
\emph{every} branch of that cone is at most \(\epsilon\).
In fact \([T]\), with the topology of finite initial packet
sequences, is a nonempty closed subspace of Baire space.
The closed sets
\[
 \left\{b:\ \forall m\geq n,\
       \sum_{i=n}^{m}\mu_i r_T(b\!\upharpoonright i)\leq\epsilon\right\}
\]
cover \([T]\) by \eqref{eq:branch-budget}. The Baire theorem gives
a nonempty cylinder included in one of these sets. Extending its
stem to depth at least \(n\) gives the desired cone. In particular
the finite-sum bounds on \emph{all its nodes} are ground-model
statements. These bounds, rather than an unsupported absoluteness
assertion about all infinite branches, apply to a generic branch.

\subsection{Dense fronts and countable fusion}

We record the precise fusion argument, since unrestricted successive
choices of a rich subset need not yield a rich intersection.

\begin{lemma}[Small-tail dense front]\label{lem:weighted-front}
 If \(D\) is open dense and \(\epsilon>0\), there is a stronger tree
 with the same stem as \(T\), and a front of nodes on this tree,
 such that at each front node \(t\) the descendant tree is an
 actual condition \(T_t\in D\) with stem \(t\) and uniform total
 tail charge at most \(\epsilon\). At every node before the front
 the original minimum \(r_T\) is unchanged. If \(D\) is the set
 of conditions deciding a name with a finite range, the same
 construction can arrange one common value at the whole front.
\end{lemma}

\begin{proof}
 Call a node a stop if its cone allows a strengthening in \(D\)
 with that exact stem and with uniform tail charge at most
 \(\epsilon\). Such a strengthening is an actual condition.
 Rank these stop nodes first. Then rank a node whenever its
 successors already ranked contain a subrow with the original
 minimum \(r_T\). If the stem were unranked after this closure,
 the unranked successors at every unranked node would contain a
 subrow with minimum \(r_T\), by the two-class Ramsey thinning.
 Keeping these rows gives an actual condition with unchanged
 charges, every node of which is unranked. But density, followed
 by the uniform small-tail cone argument, gives a stop node in
 this very tree, a contradiction.

 At each ranked node before a stop, keep a same-minimum row of
 strictly lower-ranked successors. There is no infinite strictly
 descending sequence of ranks, so every branch reaches a stop.
 At each stop graft one of its actual chosen witness trees. A
 branch incurs a finite prefix of original charges followed by a
 tail bounded by \(\epsilon\), and is therefore a legal branch of
 the grafted condition. No new packet is inserted in a descendant
 tree belonging to a different first successor. If the front
 carries finitely many values, work back through these ranks:
 color successors by the value selected in their lower-ranked
 subfront and retain a same-minimum homogeneous row. This gives
 one common finite value at every final stop.
\end{proof}

Here and below a finite vector of bounded name values can be taken
as a single finite-valued name in the last assertion. For level
fusion, apply the lemma in each actual subtree at depth
\(|s(T)|+j\), retaining all earlier rows. The subtrees have
incompatible stems, so their simultaneous grafting is literal.
In particular, let \(T_j\) be a sequence of these refinements,
with \(\epsilon_j=2^{-j-1}\), fixing all rows below
\(|s(T)|+j\). Its stabilized successor row at depth
\(|s(T)|+n\) is the row in \(T_{n+1}\). The tree with exactly
these rows is contained in every \(T_j\) and has a rich row at
every reachable node. On any of its branches, at stage \(j\)
the cost before the selected front was unchanged; the whole
new cost after the front is at most \(\epsilon_j\).
Consequently its final total cost is bounded by its initial
total cost plus \(\sum_j\epsilon_j\). For example, assign a
coordinate at which the cost changed to the last stage at which
it changed; all coordinates assigned to stage \(j\) are in
that stage's bounded tail. The unchanged coordinates are paid
by the initial branch. This proves \eqref{eq:branch-budget}
for the actual fusion. It does not permit arbitrary
countable intersections of successor rows.

To prove properness, fix a sufficiently large ambient structure
and a countable elementary submodel containing the parameters
and a choice of the preceding operation. Enumerate its dense
requirements. At stage \(j\) do the above level refinement for
its \(j\)-th dense set; for an arbitrary dense set use its open
downward closure and choose an original dense condition above
each selected stop witness. The entire selection is a countable
operation. Since the current tree, dense set, and level are in
the countable submodel, it may be made in that model, and the
countably many corresponding dense witnesses belong to it.
The resulting fusion is a master condition. Indeed every
stronger condition has a branch extending the fusion stem. At
the relevant stage that branch encounters a selected stop,
and a further cone of the stronger condition is compatible
with its actual selected witness in the dense set. This proves
predensity of the old-model part of every dense requirement.

\subsection{The Laver property}

We give the localization proof, including the conversion to
arbitrary growing widths. Let a name \(z\) take values in a
ground sequence of finite alphabets \(L_j\).
For any fixed free arity \(d>0\) and any map
\[
     c:[Y]^d\longrightarrow\prod_j L_j,\qquad Y\in\mathcal U,
\]
one can thin to \(H\in\mathcal U\), \(H\subseteq Y\), such that the
values of \(c(P)(j)\) for \(P\in[H]^d\) occupy at most
\(2^{j+1}\) values. Indeed for each finite \(A\) and each \(j\)
homogenize the residual \((d-|A|)\)-element sets above \(A\) by
the finite-exponent Ramsey property. If \(|A|\leq d\), its
homogeneous value is denoted \(v(A,j)\). Choose a selective
diagonal \(H=\{x_0<x_1<\cdots\}\) so that every \(y\in H\) above
\(x\in H\) lies in the residual homogeneous sets for all
\(A\subseteq x+1\) and all \(j\leq x\) (finite intersections
at each \(x\)). For a given \(P\), use
\(A=P\cap\{x_0,\ldots,x_j\}\). Since \(x_j\geq j\), the remaining
points of \(P\) lie in the desired residual carrier; consequently
\(c(P)(j)=v(A,j)\). There are at most \(2^{j+1}\) possible \(A\)'s.
Applied to the chosen lifts of a rich row, this proves the same
bound while retaining its exact minimum.

Choose an injection \(e\) from the countable set of all possible
finite packet sequences into \(\omega\). By the finite-valued
version of Lemma~\ref{lem:weighted-front} and the preceding
fusion, refine the starting condition to one such that the
cone at each actual node \(t\) decides the vector
\((z(j):j\leq e(t))\). One runs the level construction for these
node-dependent finite vectors; all earlier decided cones retain
their decisions under strengthening.

For every successor packet at a given node \(t\), read the
finite vector decided by the child cone, supplementing its
undefined later coordinates by a fixed dummy value in \(L_j\).
Apply the fixed-arity selective slalom just proved to these
successor readings and prune every row at its same minimum.
Thus for each \(t,j\) there is a set \(M_t(j)\subseteq L_j\) of
size at most \(2^{j+1}\) containing the \(j\)-th values supplied
by all retained successors of \(t\). The pruned tree is a
condition, since every minimum is unchanged.

On a branch, consider the first node whose address is at least
\(j\); such a node exists because addresses are distinct. If
it is the stem, \(z(j)\) was already decided there. Otherwise
its parent has address less than \(j\). There are at most \(j\)
such parents in the whole tree, so a global menu of size at
most
\[
           g(j)=\max\{1,j\,2^{j+1}\}
\]
is obtained by the union of their \(M_t(j)\)'s (or by the stem's
single value). This bounds the \emph{forced} value, not just
values on old branches: every stronger condition has a branch,
and the first address crossing on that branch gives a further
cone forcing one of these values, so the menu holds densely
below the pruned tree.

Finally let \(w(j)\to\infty\) be any positive demanded width.
Choose successive finite intervals \([c_n,c_{n+1})\), starting
sufficiently late, such that \(w(j)\geq g(n)\) for every
\(j\geq c_n\). Encode the actual tuple of all name values on
each interval as one member of a finite alphabet. Apply the
fixed-width argument to these tuple names. Project the resulting
menu on block \(n\) to the separate coordinates; each projected
menu is of size at most \(g(n)\), hence meets \(w(j)\).
The finitely many initial coordinates can be decided by a
further strengthening. This is the ordinary Laver property
for a bounded name on any prescribed nonzero condition:
intersect its names with that condition, pad the complement
with a default finite-alphabet value, and carry out the argument
below a packet tree in the corresponding Boolean cone.

\subsection{Permanent old-actor and finite-menu estimates}

Let \((Q_n)_{n<\omega}\) be the generic sequence of packets.
Order \(B_n\) and \(Q_n\) increasingly and let \(F\) be the union
of these row bijections \(B_n\to Q_n\). This is the actual map
in the generic extension; the packets in different rows are
not required to be disjoint.

For \(a\in\mathcal E\) prune every row at its exact minimum by
requiring its free carrier to avoid \(a\), and retain only the
original literal lifts of these free bases. This is a dense
same-minimum refinement and every packet then meets \(a\) in
at most the minimum number of anchor points. Further choosing
a uniform-budget cone gives a dense family with the same
estimate and ground-model finite cost bounds. The generic
filter meets it, so the relevant minimum-rank sequence of the
actual generic branch has summable weighted cost, and
\begin{equation}
              \sum_{n}|Q_n\cap a|\,\mu_n<\infty.
 \label{eq:old-actor-bound}
\end{equation}
The finite stem contributes only a finite amount. The condition
and its rank sequence can depend on \(a\); we do not assert a
single charge sequence for all old actors.

We next prove the permanent estimate for a ground-model book
of finite menus. At coordinate \(n\) let \(\mathcal M_n\) be a
family of at most \(h(n)\) subsets of \(k_n\). Positions are
always the increasing indices in the \emph{literal} packet at
that row, not the coordinates of an abstract representation.

\begin{lemma}[Permanent menu poison]\label{lem:weighted-poison}
 Below any condition there is a strengthening and one old
 \(a\in\mathcal E\) such that, at every node \(t\) above its
 stem of depth \(n\), for every allowed packet \(Q\) and every
 \(B\in\mathcal M_n\),
 \[
     |B|>r_T(t)+h(n)
       \quad\Longrightarrow\quad
     \exists j\in B\ (Q(j)\in a,\ Q(j)>n).
 \]
 Here \(r_T\) is the new tree's own minimum. The strengthened
 tree still satisfies the branch budget condition.
\end{lemma}

\begin{proof}
 Consider one node of an old tree with arity \(k\), old
 minimum \(r\), an actual lift \(Q(P)\) based on a free carrier
 \(Y\in\mathcal U\), and a menu of width \(h\). If a menu entry
 has more than \(r+h\) positions, it contains more than \(h\)
 free positions, since there are only \(r\) other positions.
 Choose one free position in each such entry. The resulting
 mask on the increasing free base marks at most \(h\) positions
 and leaves at least one position unmarked: if there is any
 high entry, the number of free positions is greater than
 \(h\), and if there is none choose the empty mask. There are
 only finitely many masks because the free arity at this node
 is fixed. Ramsey thinning of the free bases gives one
 \emph{constant} mask for this node on a common carrier in
 \(\mathcal U\), without changing its literal lift. Perform
 this for every node of the old countable tree.

 Choose \(H\in\mathcal U\) almost contained in all these
 resulting carriers, by selectivity. Maximality of \(\mathcal E\)
 gives one member \(a\in\mathcal E\) with \(C=a\cap H\) infinite.
 As \(a^c\in\mathcal U\), there is a selective thinning
 \(J\in\mathcal U\), \(J\subseteq H\setminus C\), whose
 consecutive gaps contain arbitrarily many elements of \(C\)
 eventually. Explicitly, for each \(m\) homogenize the pairs
 \(x<y\) of a \(\mathcal U\)-large subset of \(H\setminus C\)
 according to whether \((x,y)\cap C\) has at least \(m\) points.
 The alternative of a homogeneous set with too few points is
 impossible, since \(C\) is infinite and a homogeneous
 \(\mathcal U\)-set is unbounded. A selective
 pseudointersection (or diagonal thinning) of these homogeneous
 carriers has the stated eventual gap property.

 At a given node, let its constant mask mark \(m\leq h\)
 positions. First discard a finite beginning of \(J\) so
 that the remaining carrier and all the needed \(C\)-points
 above a cutoff belong to that node's old carrier. Increase
 the cutoff beyond \(n\). The initial available gap and every
 subsequent gap between retained free points can be made to
 contain at least \(m\) eligible \(C\)-points, and the final gap
 is infinite. Given any \((k-r-m)\)-element free base in this
 thinned carrier, insert points from \(C\) in the marked
 positions of the mask, in the exact order and above \(n\);
 using the stipulated gaps accomplishes this. The resulting
 \((k-r)\)-element base belongs to the original carrier.
 Use \emph{its original literal packet} \(Q(P)\). No successor
 packet is newly invented, and no descendant is altered by
 changing the physical first packet. Reclassify the inserted
 \(m\) points as anchors in the one actor \(a\). It follows
 that the new row is \((r+m)\)-rich and its minimum
 \(r'\) satisfies \(r\leq r'\leq r+m\leq r+h\).
 Every high menu entry relative to \(r+h\) was met at a
 marked position, now occupied by a point of \(a\) above \(n\).
 In particular every entry of size larger than \(r'+h\)
 is so met.

 The choices at all nodes form a literal subtree. On any of
 its branches the original charge is summable, and the
 extra charge is at most the finite quantity
 \(\sum_n h(n)\mu_n\) from \eqref{eq:weight-budget}. Therefore
 it satisfies \eqref{eq:branch-budget}. This is the claimed
 stronger condition with one and the same actor \(a\).
\end{proof}

For a specified actual old menu book, Lemma~\ref{lem:weighted-poison}
and the uniform-budget cone argument give a dense family whose
minimum-rank sequence has a genuine summable cost receipt on
the new generic branch. The poison is a permanent statement
about the exact packets and the exact old menu entries; it is
not an assertion that a ground-model ultrafilter remains
selective in a later extension.

In a further Laver-preserving extension, let \(X\in\mathcal A
\setminus\mathcal E\). The bounded finite-alphabet hit name is
\[
        B_n^X=\{j<k_n:Q_n(j)\in X\}\subseteq k_n .
\]
By the Laver property relative to the stage where the source
and packet parameters were set, choose an old menu book
\(\mathcal M_n\subseteq\mathcal P(k_n)\) with
\(|\mathcal M_n|\leq h(n)\) and \(B_n^X\in\mathcal M_n\).
The filter met the permanent poison family for this very
book. Its witness actor \(a\) lies in \(\mathcal E\).
Since \(X\cap a\) is finite, for all sufficiently large \(n\)
there is no point of that intersection above \(n\). Hence
\begin{equation}
                |B_n^X|\leq r_T(t_n)+h(n)
                \quad\hbox{eventually},
 \label{eq:new-actor-bound}
\end{equation}
where \(t_n\) is the actual generic node and \(T\) is the
specified poison condition. The ground-model finite budget
receipts for this condition ensure summability of its actual
new rank sequence. Since every selected source point on
\(B_n\) has weight at most \(\mu_n\),
\[
 \sum_{j\in F^{-1}[X]}v(j)
       \leq \text{a finite initial charge}
                +\sum_n\mu_n\bigl(r_T(t_n)+h(n)\bigr)<\infty .
\]
Equation~\eqref{eq:old-actor-bound} proves the corresponding
assertion for \(X\in\mathcal E\). For any finite set of target
points the number of inverse images in a row is at most its
cardinality, by the rowwise bijection, so its inverse image is
also summable by \eqref{eq:weight-budget}. Closure under finite
unions and subsets now gives the conclusion for the entire
generated ideal. This completes the proof of
Theorem~\ref{thm:weighted-local}.

\paragraph{Formalization scope.}
The ambient Lean development formalizes the arbitrary fixed
tall-summable row partition, the literal rich-tree forcing,
properness and Laver localization, the permanent arbitrary
finite-menu estimate, and the generated-ideal reduction under
the actual relative Laver-capture hypothesis. The native
first-order development of the whole forcing iteration uses
the canonical dyadic rows, so its final object-language
consistency theorem has that fixed source. The broader
mathematical simultaneous all-source theorem uses the
variable-weight bookkeeping and relative tail preservation
discussed separately in the next sections.

\section{The global summable-ideal countermodel}
\label{sec:global-summable-countermodel}

Write $k_n=2^n$ and let
\[
  W=\bigcup_{n<\omega}\bigl(\{n\}\times k_n\bigr),
  \qquad
  \mu(D)=\sum_{n<\omega}\frac{|D\cap(\{n\}\times k_n)|}{2^{n+1}}.
\]
We use the fixed ideal $\mathcal S=\{D\subseteq W:\mu(D)<\infty\}$.
Every point of $W$ has strictly positive weight, the largest weight on
the $n$th row tends to zero, and the weight of each complete row is
$1/2$.  Thus $\mathcal S$ is a proper tall summable ideal.  It is
$F_\sigma$, since each set $\{D:\mu(D)\leq j\}$ is closed in $2^W$.
This is the source denoted by $\mathcal J_{\rm dy}$ in the introduction.

The following theorem is the global consequence of the local weighted
packet construction proved in the preceding section.

\begin{theorem}[Fixed-source countermodel]
\label{thm:global-fixed-source}
Over a ground model of $\mathrm{ZFC}+V=L$, there is a proper
countable-support forcing extension in which
\[
  \forall\mathcal A\,
  \bigl(\mathcal A\text{ is an infinite MAD family on }\omega
  \ \Longrightarrow\ I(\mathcal A)\leq_K\mathcal S\bigr).
\]
The underlying ideal $\mathcal S$ is fixed before the iteration begins;
only the reducing map depends on $\mathcal A$.  In particular, the
extension has no Laflamme MAD family.
\end{theorem}

\subsection{The precise local input}

Put $h(n)=n+1$.  A ground menu is a sequence $M=\langle M_n:n<\omega\rangle$
such that $M_n\subseteq\mathcal P(k_n)$ and $|M_n|\leq h(n)$.
The local rich-packet forcing associated with an infinite MAD family
$E$, under CH, has the following properties.  The forcing is proper,
separative, has cardinality at most the continuum, and has the Laver
property.  It adds finite packets $Q_n\subseteq\omega$ of cardinality
$k_n$, with increasing enumerations $q_n:k_n\to Q_n$.  Denote by
$F:W\to\omega$ the map $F(n,j)=q_n(j)$.  It satisfies:

\begin{enumerate}
\item For every $a\in E$, $\mu(F^{-1}(a))<\infty$.
\item For every menu $M$ in the model before this factor, there are
$a\in E$, a function $r:\omega\to\omega$, and $N<\omega$ such that
\[
  \sum_n\frac{r(n)}{2^{n+1}}<\infty
\]
and, for every $n\geq N$ and every $B\in M_n$, either
\[
  |B|\leq r(n)+h(n)
\]
or there is a $j\in B$ with $q_n(j)\in a$ and $q_n(j)>n$.
\end{enumerate}

The second clause is a permanent certificate: once the factor generic
is chosen, it concerns its actual finite packets, one old actor, one
actual budget function and the old finite menu.  In particular the
certificate continues to hold in further set-forcing extensions.  It
does not quantify over a generic future almost-disjoint family.
Convergence of the nonnegative dyadic series is equivalently a uniform
finite bound on its partial sums, so that its witness is also preserved.
The local proof uses the same actor $a$ for the entire tail of the
menu, not a sequence of different witnesses $a_n$.

The requirement of CH for the rich-packet forcing is used to obtain
the actual selective ultrafilter avoiding $I(E)$ and to control its
size.  When the decoded object is not an infinite MAD family, one can
use ordinary Laver forcing instead.  Both alternatives have all the
forcing-theoretic properties just listed; the weighted certificate is
only needed in the rich case.

\subsection{A genuine history-dependent iteration}

Set $\kappa=\omega_1$ and $\gamma=\omega_2$ in the ground model.
Fix a diamond sequence $\diamondsuit(S^\gamma_\kappa)$ in $L$
\cite{Jensen1972}, a pairing injection
$\pi:\gamma\times\gamma\to\gamma$, and a ground well-order supplied
by $V=L$.  The diamond sequence will guess names, not merely their
eventual values, and it is fixed before the iteration.

We define a countable-support iteration
$\langle P_\alpha,\dot Q_\alpha:\alpha<\gamma\rangle$.
For each strict prefix $\beta$, whenever a dense subset of $P_\beta$
of cardinality at most $\kappa$ exists, choose the first such subset
and a $\kappa$-indexed enumeration in the fixed ground well-order.
Denote this dense pool by $D_\beta$ (allow repetitions in the
enumeration).  Below we verify that the required pools exist for every
$\beta<\gamma$.  This selection at $\beta$ depends only on the forcing
already constructed there, and therefore has an unambiguous meaning
at later stages.

At $\alpha\in S^\gamma_\kappa$, the diamond guess is parsed using
$\pi$ as a putative name for a subset of $\alpha\times\omega$.
A coded edge consists of a digit $(\xi,n)$ and an occurrence
$(\beta,\eta)$ of a condition in the canonical enumeration of
$D_\beta$, with all coordinates below $\alpha$.  We interpret only
occurrences from the actual earlier history, and only valid condition
codes.  The interpreted graph is an actual simple $P_\alpha$-name
whose entries use checked elements of $\alpha\times\omega$ and
conditions of $P_\alpha$.  Nondecodable guesses are assigned the
empty name.  The same rule at off-stationary stages also supplies the
empty name.

In the $P_\alpha$ extension, form the range of the sections of this
decoded graph.  If it is an infinite MAD family and a rich-packet
forcing as above is available for it, choose such a forcing; otherwise
choose ordinary Laver forcing.  This is a fixed definable rule on the
parameters and the previous history.  The maximum principle gives a
single triple of $P_\alpha$-names for the carrier, order and greatest
condition which is forced to satisfy this rule.  We choose the first
such triple in the ground well-order.  Consequently the iteration
does not rely on access to the eventual terminal family, on a
selection made after observing the generic, or on guessing a set at
an earlier stage at which its name cannot yet be interpreted.

We record the standard preservation and cardinal estimates, including
their dependence on the genuine earlier-history construction.

\begin{lemma}
\label{lem:global-prefix-estimates}
Each $P_\alpha$ is proper and has the Laver property.  If
$\alpha<\gamma$, then $P_\alpha$ has a dense subset of cardinality at
most $\kappa$ and forces CH.  The terminal forcing is $\gamma$-cc,
preserves $\gamma$, and forces $2^{\aleph_0}\leq\gamma$.
For every $\lambda\leq\gamma$ with $\operatorname{cf}(\lambda)>\omega$,
every real in the $P_\lambda$ extension is already a real from a strict
prefix extension.
\end{lemma}

\begin{proof}
Every possible evaluated factor is proper and has the Laver property,
regardless of whether its decoded object is a MAD family.  The
countable-support iteration theorems for properness and the Laver
property therefore apply to these actual names (for Laver preservation,
see \cite[Theorem 2.12, p.~207]{Shelah1982}; also \cite[pp.~89--90]{ShelahSpinas1998}).  In particular no
limit-stage localization property is supplied as an additional
hypothesis.

Induct on $\alpha<\gamma$ for the density estimate.  The zero stage is
trivial.  At a successor, properness and a dense ground basis of size
$\kappa$ imply CH in the preceding extension.  Indeed, for a real
name one can strengthen using a countable elementary-submodel master
condition; the relevant bit decisions then have countably many
possible coefficients from the given dense basis.  Ground CH bounds
the number of such countable coefficient books by $\kappa$.  This
gives $2^{\aleph_0}\leq\kappa$ in the prefix extension, and properness
preserves $\omega_1$.  The next factor has size at most the continuum
there, hence admits a name for an injection into $\check\kappa$.
Choosing names for the corresponding conditions below the given
basis shows that the two-step forcing again has density at most
$\kappa$.

At a limit of uncountable cofinality, every condition has bounded
support, so the union of the earlier dense pools is dense and has
cardinality at most $\kappa$.  At a countable-cofinality limit, choose
a cofinal sequence $\beta_n$.  We spell out the countable-basis
argument, as counting arbitrary raw forcing names would be
insufficient.  Work in the regular-open completion and let
$e_{\beta_n}$ be the complete embedding of the corresponding prefix
completion.  Given a condition $p\in P_\alpha$, choose a countable
elementary submodel containing $p$, the cofinal sequence and the dense
bases, and an elementary-submodel master condition $q\leq p$.  For
each $n$ the lower-stage dense test consisting of those
$d\in D_{\beta_n}$ with either $d\leq p\restriction\beta_n$ or
$d\perp p\restriction\beta_n$ lifts to a dense test in $P_\alpha$.
The master condition implies that $q$ lies below
\[
   b_n=\bigvee\{e_{\beta_n}(d):d\text{ is in the countable model's
   dense test and }d\leq p\restriction\beta_n\}.
\]
The incompatible part of the test is disjoint from $q$.
Thus $0<q\leq\bigwedge_n b_n\leq p$; the final inequality follows
from the coordinatewise order at the countable-support limit and the
cofinality of the sequence of prefixes.  There are at most $\kappa$
possible countable lists of coefficients from any given
$D_{\beta_n}$, and hence at most $\kappa^{\aleph_0}=\kappa$ sequences
of such lists.  Choose one condition below each nonzero corresponding
meet.  These choices give a dense set of size at most $\kappa$.
This completes the induction and verifies the CH assertion at every
proper prefix.

For the terminal chain condition, apply the generalized
$\Delta$-system lemma to the countable supports of $\gamma$ many
conditions, using CH.  The common root is bounded below $\gamma$.
Thin to a common compatible strengthening of the root-prefix
restrictions from its dense basis of size $\kappa$; after discarding
at most $\kappa$ conditions, supports outside this prefix are pairwise
disjoint.  Two conditions in the remaining family are compatible by
amalgamating their common strengthened prefix and the disjoint tails.
This proves the $\gamma$-cc.  Properness and the chain condition
preserve $\kappa,\gamma$.  At $\gamma$, every real is read from a
strict prefix as proved next, and the strict prefixes have continuum
$\kappa$.  There are $\gamma$ prefixes, giving the desired upper
bound for the terminal continuum.

Finally, suppose $\operatorname{cf}(\lambda)>\omega$ and fix a real
name at $P_\lambda$.  Strengthen an arbitrary condition to a master
condition for a countable elementary submodel containing the name
and its bit-decision antichains.  The model's countably many relevant
conditions from the antichains have supports contained in one
bounded prefix $\beta<\lambda$.  They are predense below the master
condition, so that below this condition the entire real is given by
a $P_\beta$-name.  The conditions for which such a strict prefix exists
are dense.  This proves the reading assertion, including at the
intermediate uncountable-cofinality diamond stages; a bare chain
condition at $\lambda$ is not being used for this last assertion.
\end{proof}

\subsection{Reflection at the exact guessed stage}

\begin{lemma}[Name-accurate reflection]
\label{lem:name-accurate-mad-reflection}
In a terminal generic extension, let $\mathcal A$ be any infinite
MAD family.  There is an $\alpha\in S^\gamma_\kappa$ such that the
actual family decoded at stage $\alpha$ is an infinite MAD family
$E$ in the prefix extension, and $E\subseteq\mathcal A$ as viewed
in the terminal extension.
\end{lemma}

\begin{proof}
Write $G$ for the terminal generic and $G_\beta$ for its prefix
generic.  By Lemma~\ref{lem:global-prefix-estimates}, in the terminal
extension choose a surjective enumeration
$\langle a_\xi:\xi<\gamma\rangle$ of $\mathcal A$, allowing
repetitions.  Let $X\subseteq\gamma\times\omega$ be its incidence
graph.

First construct a club of suitable reflection points in the terminal
extension.  For every $\xi<\gamma$, choose a bound on a strict prefix
from which $a_\xi$ is read.  For every $\beta<\gamma$, the set of
infinite subsets of $\omega$ in the prefix extension
$V[G_\beta]$ has cardinality at most $\kappa$.  For each such set $x$,
choose an index $\xi_x$ with $|x\cap a_{\xi_x}|=\infty$.
A single bound below $\gamma$ covers all these indices for each
$\beta$, since $\gamma$ remains regular.  Take a club on which the
two resulting bound functions are closed.  Also require that the
initial enumeration contains a fixed countably infinite set of
distinct members of $\mathcal A$, which is a bounded requirement.
At any point $\alpha$ of this club with cofinality $\kappa$, the
first $\alpha$ sections are individually reals of $V[G_\alpha]$,
and together they contain an infinite AD subfamily meeting every
infinite set of $V[G_\alpha]$ infinitely in some member: every such
set is read from some earlier $\beta<\alpha$ by the last clause of
Lemma~\ref{lem:global-prefix-estimates}.  This argument by itself
does not yet show that their range is an actual set of
$V[G_\alpha]$; that is supplied by the name reflection below.

Because $P_\gamma$ is $\gamma$-cc, the terminal club just obtained
has a ground club subset.  To see this, bound in the ground model
the possible values of the least point of the named club above
each ordinal, using an antichain of cardinality less than $\gamma$.
Closure points of the resulting ground bound function lie in the
club in the generic extension.  One may work below a member of the
generic forcing the club property.

Choose a ground simple name for the actual incidence graph $X$.
For each $(\xi,n)$ choose a deciding maximal antichain from the
dense union of the canonical strict-prefix pools and retain its
positive coefficients.  Each coefficient is a condition in some
$D_\beta$; encode it by its occurrence in the fixed enumeration of
that pool.  The name has at most $\kappa$ coefficients for each
digit.  We may code all occurrences of a condition in the
canonical pools: it is enough that every coefficient relevant to
a digit below $\alpha$ has at least one occurrence below $\alpha$.
For every $\xi$, there is a strict bound for the earlier occurrence
ranks needed for all its countably many digits.  Take the ground
club of closure points of these bounds.  Also intersect the
ground club of points closed under the fixed pairing injection
and its decoding: on these points a tuple of ordinals is coded
below $\alpha$ exactly when all its coordinates are below
$\alpha$.  Such a club exists by closure under the pairing and its
partial inverse coordinates; the finite nesting used for the
four coordinates adds no new issue.

We have now obtained one actual ground code $B\subseteq\gamma$
for this entire name and a ground club incorporating the
reflection, occurrence and pairing requirements.  By the fixed
$\diamondsuit(S^\gamma_\kappa)$ sequence, choose $\alpha$ in the
intersection with $S^\gamma_\kappa$ at which the guess is exactly
$B\cap\alpha$ (and above $\kappa$).  At this actual stage, every
positive coefficient of every digit $(\xi,n)$ with $\xi<\alpha$
can be recovered from the guess using an earlier pool, and no
spurious coefficient is introduced.  Hence the decoded name is
a simple $P_\alpha$-name, and its evaluated graph is exactly
$X\cap(\alpha\times\omega)$: the earlier conditions belong to
$G_\alpha$ exactly when their terminal images belong to $G$.
All decoding uses the same history and the same selected
enumerations as the iteration at stage $\alpha$.

The range of the decoded sections is consequently a set
$E\in V[G_\alpha]$, and its members are precisely the first
$\alpha$ members of $\mathcal A$.  It contains the fixed infinite
seed, is AD, and is maximal in the prefix extension by the earlier
witness-closure argument; infinitude of the relevant intersections
is absolute between the two extensions.  Thus $E$ is an infinite
MAD family there, and the actual stage rule selects a rich-packet
factor, not its fallback, because CH holds in this prefix.
\end{proof}

\subsection{Terminal preservation of the fixed-source reduction}

\begin{proof}[Proof of Theorem~\ref{thm:global-fixed-source}]
Take an arbitrary final infinite MAD family $\mathcal A$ and its
actual reflected stage $\alpha$ from
Lemma~\ref{lem:name-accurate-mad-reflection}.  Fix the map
$F:W\to\omega$ and the rich-packet sequence supplied at that stage.
The old witness family $E\subseteq\mathcal A$ is an actual MAD in
the intermediate model.  The local old-actor certificate gives
$F^{-1}(a)\in\mathcal S$ for each $a\in E$.

If $x\in\mathcal A\setminus E$, form in the terminal model the
sequence
\[
  B_n(x)=\{j<k_n:q_n(j)\in x\}.
\]
Each $B_n(x)$ is an element of the ground finite alphabet
$\mathcal P(k_n)$.  Encode these finite alphabets with ground
natural-number bounds.  The Laver property of the entire
iteration captures this bounded sequence, eventually, by a
single ground menu $M$, of widths at most $h(n)=n+1$.
For completeness, the usual exponential-width version implies this
width: group the coordinates into finite successive blocks starting
far enough out that $h(n)\geq 2^m$ on the $m$th block, encode each
block as one bounded finite-alphabet coordinate, capture the block
values by at most $2^m$ possibilities, then project the block menu
back to its coordinates.  Any initial finitely many coordinates are
irrelevant to the tail certificate.
It is important that the menu is in the original ground model,
so it is also in the intermediate model at $\alpha$; it need not
be constructed by a separate tail forcing over the richer
intermediate model.  Apply the permanent certificate of the
rich factor to this actual menu.  It supplies $a\in E$, one
summable budget $r$ and a finite cutoff.  Since $x\cap a$ is finite,
after increasing the cutoff we have $x\cap a\subseteq n$.  For
every later $n$, $B_n(x)\in M_n$, and the alternative
$q_n(j)\in a$, $q_n(j)>n$, $j\in B_n(x)$ is impossible.  Hence
\[
  |B_n(x)|\leq r(n)+n+1
\]
on the entire remaining tail.  Consequently
\[
  \mu(F^{-1}(x))
    =\sum_{n<\omega}\frac{|B_n(x)|}{2^{n+1}}
    <\infty.
\]
This uses only the old menu certificate and the finite AD
intersection in the terminal model; no new choice of local
forcing is made after $x$ is observed.

Thus $F^{-1}(a)\in\mathcal S$ for every $a\in\mathcal A$.
Every fiber of $F$ has at most one point per row, so it has
finite $\mu$-mass.  Inverse images commute with finite unions
and are monotone; hence all of $I(\mathcal A)$ reduces to
$\mathcal S$.  The argument uses the same fixed $W,k_n$ and
weights for every terminal $\mathcal A$, proving the asserted
universal statement.

For the Laflamme conclusion, define
$J_F=\{x\subseteq\omega:F^{-1}(x)\in\mathcal S\}$.
This is a proper ideal containing $\mathrm{Fin}$ and
$I(\mathcal A)$, since $F^{-1}(\omega)=W$ is not in
$\mathcal S$.  The inverse-image map from $2^\omega$ to $2^W$
is continuous, so $J_F$ is $F_\sigma$.  This is exactly the
failure of the Laflamme property.
\end{proof}

\paragraph{A mathematical comparison with fixed harmonic and density
sources.}
Order the grid row by row, identifying row $n$ with the consecutive
interval $[2^n-1,2^{n+1}-1)$ of $\omega$.  On this interval
$2^{-(n+1)}\leq 1/(j+1)\leq 2^{-n}$, so the transported
$\mathcal S$ is the usual harmonic summable ideal (the two weights
differ by at most a factor of two).  Also $\mathcal S$ is contained
in the transported asymptotic-density-zero ideal.  Indeed, the
mass tail after a fixed row $a$ can be made less than any
$\varepsilon>0$, and for every later row $n$ the number of its
tail points up to the end of row $n$ is at most
$2^{n+1}\varepsilon$.  Any physical initial segment ending in
row $n$ has length at least $2^n-1$; the contribution of the
fixed earlier rows divided by this length tends to zero, and
$\varepsilon$ is arbitrary.  Thus the corresponding mathematical
Kat\v{e}tov reductions to these named sources follow in the same
model.  The literal grid and fixed dyadic source are the primary formal
endpoint.  The asymptotic-density-zero reduction is also separately
verified in \nolinkurl{NativeDensityZeroTransfer.lean}: its actual
finite-cardinal predicate requires that, for every internal finite
$m$, all sufficiently large internal initial segments $k$ satisfy
$|m\times(Y\cap k)|\leq |k|$.  The object sentence
\texttt{noZMadSentence} expresses this reduction for every infinite
MAD, and the theorem \nolinkurl{fixed_dyadic_implies_no_z_mad}
proves it in the same actual model.
The literal harmonic formulation is also verified: the theorem
\nolinkurl{fixed_dyadic_implies_harmonic_all_mad} proves the
same-model comparison with the ideal
$\{X\subseteq\omega:\sum_{j\in X}(j+1)^{-1}<\infty\}$.
Its internal arithmetic formulation uses finite tagged token sets,
finite products of the denominators $j+1$, and cardinal comparisons,
rather than an external summation over the natural numbers of a
possibly nonstandard model.

\paragraph{A cardinal-value observation.}
The same mathematical construction has
\(\mathfrak b=\mathfrak c=\omega_2\).
Indeed every rich-packet factor adds a dominating function:
take the maximum of the generic packet at each level. Given an
old \(g\in\omega^\omega\), prune the free carrier at every node of
level \(n\) above \(g(n)\), keeping actual lifts at the same minimum.
A free position always remains, so every retained packet has maximum
greater than \(g(n)\); the branch charges are unchanged. This
establishes eventual domination densely. The fallback Laver factors
also add dominating reals. Every family of fewer than \(\omega_2\)
terminal reals is contained in a bounded prefix by the bounded-reading
assertion and regularity of \(\omega_2\); a later factor dominates it.
Since the terminal continuum is at most \(\omega_2\), equality follows.
In particular the construction gives a negative instance of the
existence question for Laflamme families under
\(\mathfrak c<\aleph_\omega\), including the \(\mathfrak b=\mathfrak c\)
subcase raised by Raghavan \cite{Raghavan2014}.
This cardinal-value observation is a mathematical consequence of
the forcing proof, not an additional native endpoint claimed here.

\paragraph{Formal verification of the global proof.}
The actual model-level endpoint is
\begin{quote}\small\nolinkurl{StageFactor.weighted_history_final}.\end{quote}
Its assumptions are a countable ground structure satisfying
ZFC and \(V=L\), the ground CH/Hartogs data and actual diamond book
existence on \(S^{\omega_2}_{\omega_1}\).
Its conclusion is an actual set-forcing order, actual generic, and
satisfaction of the literal fixed-dyadic sentence for every infinite
MAD family. The history selector, exact name reflection, and chosen
rich stage are native proofs; the permanent local receipts are
transported by a full membership-preserving map from the genuine
immediate factor extension into the terminal extension. No
factor-generic or bounded-reading property is an extra endpoint
assumption. Section~\ref{sec:formalization} records the exact
interfaces and kernel verification. The separate ground bridge
removes the need for an externally well-founded transitive model.

\subsection{Trace-null and random-indestructibility consequences}
\label{subsec:dyadic-trace-random}

It is useful to make explicit two consequences of the fixed
dyadic source alone. Write
\[
  W=\{(n,j): n<\omega,\ j<2^n\},\qquad
  J_{\mathrm{dyad}}=
    \left\{Y\subseteq W:\sum_{n<\omega}
         \frac{|Y\cap(\{n\}\times2^n)|}{2^{n+1}}<\infty\right\}.
\]
This is a proper tall summable ideal on a countable set. Choose
once and for all a level-preserving bijection from the finite
binary tree \(2^{<\omega}\) to \(W\). The inverse image of each
\(Y\in J_{\mathrm{dyad}}\) is in \(\operatorname{tr}(\mathcal N)\):
the set of branches whose \(n\)-th prefix belongs to the inverse
image of \(Y\) is clopen of fair-coin measure
\(|Y\cap(\{n\}\times2^n)|/2^n\). These measures are summable,
so the infinitely-often set of prefixes is null by the first
Borel--Cantelli lemma (see also the summable/trace comparison in
\cite{HernandezHrusak2007}). Hence
\[
          J_{\mathrm{dyad}}\leq_K\operatorname{tr}(\mathcal N).
\]
In the fixed-source model of the preceding section, this
therefore yields \( \mathcal I(\mathcal A)\leq_K
\operatorname{tr}(\mathcal N)\) for every infinite MAD family
\(\mathcal A\).

The random-indestructibility conclusion has a direct proof
which does not rely on a converse characterization of trace
ideals. Suppose \(f:W\to\omega\) is a Kat\v{e}tov witness for
\( \mathcal I(\mathcal A)\leq_K J_{\mathrm{dyad}}\).
Given a random real \(r\), let \(j_n(r)<2^n\) encode its
initial segment of length \(n\), and consider
\[
             X_r=\{ f(n,j_n(r)): n<\omega\}.
\]
For each old \(a\in\mathcal A\) the event
\(f(n,j_n(r))\in a\) has probability
\(|f^{-1}[a]\cap(\{n\}\times2^n)|/2^n\). The sum of these
probabilities is finite. The infinitely-often event is a
ground-model coded Borel null set, and is avoided by a random
generic. The same holds for every old finite target set,
since such sets are in the generated ideal. In particular
\(X_r\) is infinite, whereas \(X_r\cap a\) is finite for each
old \(a\in\mathcal A\). No simultaneous probability-one
assertion over an uncountable collection is needed: the
random generic avoids every separate old Borel null code.
Thus the old MAD is destroyed by random forcing.

The native construction also gives these two consequences
as literal first-order consistency statements. The trace
source is the actual internally finite binary tree, with
length-tagged support sets and the library's fair-coin outer
null predicate. In the random proof, conditions are positive
completed fair-coin measurable subsets of the Cantor space,
ordered by inclusion, the usual representative presentation
of random forcing. For any actual internally finite level,
a positive condition has a positive cylinder piece.
The canonical generic set yields the actual generic bit
set, whose finite checked prefixes are read from this
density argument. For a prescribed dyadic-small old set,
the finite-tail cost bounds give arbitrarily small actual
open tail covers, and every positive condition has a
positive strengthening avoiding one of these covers.
Consequently the old actor hits are bounded, while the set
of selected images is unbounded. Thus every positive
condition forces the checked old family to cease to be MAD.
This is a direct forcing proof in the native development,
not an assumption that a real satisfying the required
avoidance property becomes available.

\subsection{A mathematical simultaneous extension to all tall summable ideals}
\label{sec:joint-all-tall-summable}

The fixed dyadic theorem above can be proved in its stated form using
only localization over the original ground model. There is also a
stronger mathematical iteration which uses localization over the
intermediate reflection stage. We state it separately, because this
additional relative-tail assertion and the variable-arity source
syntax are not supplied by the fixed-grid formal endpoint.

\begin{theorem}[Joint variable-source iteration]
\label{thm:joint-summable-source}
There is a proper countable-support forcing extension of a
constructible ground model in which, simultaneously, for every
proper tall summable ideal $I_v$ on $\omega$ and every infinite
MAD family $\mathcal A$,
\[
     I(\mathcal A)\leq_K I_v.
\]
Here $I_v=\{x\subseteq\omega:\sum_{i\in x}v(i)<\infty\}$,
where $v(i)>0$, $v(i)\to0$, and $\sum_i v(i)=\infty$.
The construction is one new iteration with joint bookkeeping for
the pair $(\mathcal A,v)$, not an assertion that every tall
summable ideal is Kat\v{e}tov-equivalent to the harmonic ideal.
\end{theorem}

\begin{proof}
We use the local weighted rich-packet theorem with a variable
sequence of finite arities. Its construction takes the arities
as data. In particular the local forcing and its menu certificate
work whenever $k_n\geq 2^n$; the rank budget is still the fixed
dyadic budget $\sum_n r(n)2^{-(n+1)}<\infty$, independently of
the arity of a row. We shall only change how source atoms are
assigned to rows, not the local budget. The ordinary fallback remains
Laver forcing. The factors are again proper, separative, have the
Laver property and size at most the continuum.

For a positive tall summable weight $v$ in an intermediate model,
construct a partition $\langle L_n:n<\omega\rangle$ of $\omega$
into nonempty finite sets, with $|L_n|\geq 2^n$, as follows.
At step $n$ include every as-yet unassigned $i$ with
$v(i)>2^{-(n+2)}$, include the least as-yet unassigned point, and
add finitely many further unused points if needed to reach the
required cardinality. There are only finitely many points above
the threshold, since $v(i)\to0$; the existence of unused points
and all further choices is immediate because only finitely many
finite rows have been chosen. The least-point rule ensures that
the rows cover all of $\omega$. Every row $L_n$ with $n\geq1$
has
\[
       \max\{v(i):i\in L_n\}\leq 2^{-(n+1)}.
\]
Indeed the preceding row already included every unused point
above that threshold. The initial row is finite and its
contribution to every sum is harmless. This construction may
be taken deterministic by choosing the least remaining points
for the filler. Let $k_n=|L_n|$, and put
$W_v=\bigcup_n\{n\}\times k_n$; write
$e_v:W_v\to\omega$ for the rowwise increasing bijection
onto the partition.

Now run the iteration of length $\omega_2$ from
Section~\ref{sec:global-summable-countermodel}, but allow every
diamond guess to have two tagged channels. The first channel
is the incidence-graph name of an enumerated candidate MAD,
with the same occurrence codes in the canonical prefix dense
pools. The second channel is a real name coding the candidate
weight sequence (for example the rational-cut real code for a
sequence of nonnegative real weights). Both channels are
decoded from exactly the same earlier history. If the
decoded family is an infinite MAD and the decoded weight
represents a proper tall summable ideal, form the above
partition in that prefix extension and select the rich-packet
factor with its actual arities $k_n$; otherwise use the fallback.
As before, by the maximum principle and the fixed
constructible well-order, this is a genuine rule selecting
one triple of ground names from the history. Prefix CH,
terminal chain condition, and bounded reading of reals are
unchanged by the modification, because their proof uses only
the four forcing-theoretic properties of the factors.

Fix a terminal pair $(\mathcal A,v)$ satisfying the hypotheses.
Every real coding $v$ appears in a bounded strict prefix.
The name-accurate reflection argument extends to the joint code:
choose the same terminal incidence-graph name as before and,
in the second tagged channel, a name for the weight code.
For the countably many digits of the weight code choose
their deciding antichains of size at most $\omega_1$ and
earlier pool occurrences. Their total number of conditions
is at most $\omega_1$, hence a single bounded ordinal is
large enough for all their earlier occurrences. Require
the club used in Lemma~\ref{lem:name-accurate-mad-reflection}
to lie above this bound and to be closed under the tagged
pairing/decoding. The one fixed diamond sequence guesses the
joint code on this club at some $\alpha$ of cofinality
$\omega_1$. Exact recovery of every coefficient of each
channel yields both the real $v$ and the infinite MAD
$E\subseteq\mathcal A$ in the actual $\alpha$th prefix
extension. The assertion that the code gives a sequence of
strictly positive reals tending to zero with divergent
sum is arithmetical in the code, and so is absolute between
the prefix and terminal extensions. Therefore the actual
factor at $\alpha$ is the rich-packet forcing for $E$ and
the partition $\langle L_n\rangle$ corresponding to this
very weight $v$.

Let $F:W_v\to\omega$ be the rowwise injection added by
this factor, and let $f=F\circ e_v^{-1}:\omega\to\omega$.
For each old member $a\in E$, the local dyadic budget
implies
\[
  \sum_{i\in f^{-1}(a)}v(i)
  \leq \sum_{i\in L_0}v(i)+
       \sum_{n\geq1}
       \frac{|F^{-1}(a)\cap(\{n\}\times k_n)|}{2^{n+1}}
  <\infty.
\]

If $x\in\mathcal A\setminus E$, form the terminal hit
sequence $B_n(x)=\{j<k_n:F(n,j)\in x\}$.
This time $k_n$ itself is a sequence of integers in
$V[G_\alpha]$ and need not be bounded by an original-ground
real. We therefore apply the Laver property of the
countable-support tail iteration from $V[G_\alpha]$ to the
terminal model. The usual factorization theorem for
proper countable-support iterations identifies the quotient
over $G_\alpha$ with the tail iteration; it is again an
iteration of proper forcings with the Laver property.
In applying factorization with countable supports, properness
of the prefix supplies the countable covering of ordinal
sets: below a master condition, an intermediate name for a
countable ordinal set is contained in the ground model's
countable collection of possible values from its elementary
submodel. Thus a named countable support of a tail
condition can be covered, after strengthening the prefix,
by a ground countable support in the original iteration.
This is the usual dense-equivalence justification for the
countable-support factorization.
Consequently the sequence $B_n(x)$, whose finite alphabets
$\mathcal P(k_n)$ are in $V[G_\alpha]$, is eventually captured
by a menu in $V[G_\alpha]$ of widths at most $n+1$.
This is exactly the model before the rich-packet factor, so
the permanent menu certificate applies to that actual menu.
It supplies one $a\in E$ and one dyadically summable budget
$r$ with
$|B_n(x)|\leq r(n)+n+1$ for all sufficiently large $n$,
since $x\cap a$ is finite and the alternative requires
a point of this intersection above $n$.

By the same comparison of row maxima, this implies
$\sum_{i\in f^{-1}(x)}v(i)<\infty$. Moreover each finite
target set has at most its cardinality many preimages per
row and hence finite $v$-mass. We conclude that
$I(\mathcal A)\leq_K I_v$. The pair $(\mathcal A,v)$ was
arbitrary in the single terminal model.

Finally, if a proper tall summable ideal has a nonnegative
presentation which permits zero weights, replace $v(i)$ by
$v(i)+2^{-(i+1)}$. This changes no small sets and gives the
strictly positive presentation used above. No additional
cardinal assumption is needed beyond the same constructible
ground and standard proper iteration/diamond argument.
\end{proof}

The same constructible-ground consistency argument used
for the fixed-source theorem applies to this modified
forcing: the stronger first-order assertion that $L$
has no transitive set model with a complete ZFC certificate
is preserved under set forcing. Thus, at the level of
the mathematical proof, the simultaneous conclusion is
consistent relative to ordinary $\operatorname{Con}(\mathrm{ZFC})$,
with no inner model containing a measurable cardinal.

\paragraph{Formalization boundary.}
The fixed-source object theorem is fully kernel-verified.
The stronger theorem just proved uses standard mathematical
countable-support tail factorization and relative Laver
preservation, and variable arity/real-weight bookkeeping.
The present native kernel proof is not asserted to establish
this stronger joint theorem. In particular, localization
from the original ground does not justify applying a ground
slalom to a newly introduced, potentially unbounded
arity sequence. The distinct mathematical and formal claims
should not be conflated.

\begin{corollary}[All proper tall analytic $P$-ideals]\label{cor:analytic-p-negative}
In the single model of Theorem~\ref{thm:joint-summable-source},
$\mathcal I(\mathcal A)\leq_K\mathcal J$ holds for every infinite
MAD family $\mathcal A$ and every proper tall analytic $P$-ideal
$\mathcal J$ on $\omega$.
\end{corollary}
\begin{proof}
By Solecki's representation theorem \cite{Solecki1999},
write $\mathcal J=\operatorname{Exh}(\varphi)$ for a lower
semicontinuous submeasure $\varphi$. Tallness implies
$\varphi(\{i\})\to0$: otherwise an infinite set of atoms of mass
at least some $\varepsilon>0$ would have no infinite subset in
$\operatorname{Exh}(\varphi)$. We may take the submeasure finite
on finite sets. Set $v(i)=\varphi(\{i\})+2^{-i-1}$. The series
$\sum_i v(i)$ diverges, since if it converged, subadditivity
and lower semicontinuity would imply
$\varphi(\omega\setminus n)\to0$, contrary to properness.
If $\sum_{i\in X}v(i)<\infty$, then by the same estimate
$\varphi(X\setminus n)\leq\sum_{i\in X\setminus n}v(i)\to0$.
Consequently $I_v\subseteq\mathcal J$, with $I_v$ a proper tall
summable ideal. Apply Theorem~\ref{thm:joint-summable-source} to
this $v$ and compose its Kat\v{e}tov map with the identity
reduction $I_v\leq_K\mathcal J$. The weights may depend on
$\mathcal J$, but the theorem provides the required reductions
in the same already-constructed terminal model.
\end{proof}
The no-inner-measurable preservation from the constructible
ground is proved in Section~\ref{sec:relative-consistency}.
This proves Theorem~\ref{thm:intro-analytic-p} at the mathematical
level, with the native scope qualification stated above.

\section{Relative consistency and the absence of inner measurables}
\label{sec:relative-consistency}

The iteration theorem must be combined with an appropriate consistency ground. It is important here not to replace ordinary syntactic consistency of ZFC by the stronger assumption that there is a countable transitive model of ZFC. We work with arbitrary models of the relational object language of set theory: their membership relations may be externally ill-founded, and their natural numbers may be nonstandard. The construction below gives the precise initial model needed by the iteration, and simultaneously guarantees the absence of an inner measurable in every set-generic extension of that model.

\subsection{An initial constructible ground from syntactic consistency}
\label{subsec:consistency-ground}

In a model $M$ of ZFC, let $\operatorname{TM}^M(X)$ say that $X$ is transitive and carries the uniform internal ZFC model certificate. The certificate is a first-order predicate. It consists of transitivity, an internal $\omega$, a set-coded membership relation on $X$, and the internally quantified satisfaction certificate for the ZFC axioms and axiom schemes. In particular, its syntax and programs range over those of the object model, not only over the externally standard instances of Separation and Replacement. A set carrying the certificate determines a model of ZFC on its inherited membership structure.

We use two properties of this certificate. First, its defining formula is available for internal Separation and Foundation. Second, it is preserved by full membership embeddings between ZF models. More precisely, if $e:M\to N$ is injective and
\begin{equation}
 y\in^N e(a)\quad\Longleftrightarrow\quad
 \exists b\in^M a\; (e(b)=y),
 \label{eq:full-membership}
\end{equation}
then $\operatorname{TM}^M(X)$ implies $\operatorname{TM}^N(e(X))$. The certificate's coded relations, internal natural numbers, and internal syntax and program data are transported by the same map. Fullness in \eqref{eq:full-membership}, rather than mere preservation of membership in the forward direction, is essential.

\begin{lemma}[Consistency ground]\label{lem:consistency-ground}
If ZFC is syntactically consistent, there is a countable model $M\models\mathrm{ZFC}+V=L$ such that
\begin{equation}
 M\models\neg\exists X\,\operatorname{TM}(X).
 \label{eq:no-transitive-certificate}
\end{equation}
Moreover, $M$ has its internal regular successor cardinals $\omega_1,\omega_2$, CH, and an internal diamond sequence on
\[
 S=\{\alpha<\omega_2:\operatorname{cf}(\alpha)=\omega_1\}.
\]
\end{lemma}

\begin{proof}
By first-order completeness, start with some model $W\models\mathrm{ZFC}$. If there is no $X$ satisfying $\operatorname{TM}^W(X)$, keep $W$. Otherwise fix such an $X$. By internal Separation, the $\operatorname{TM}$-members of $X$ form a set $B$. If $B$ is empty, take $Y=X$. If $B$ is nonempty, internal Foundation supplies a membership-minimal $Y\in^W B$. Since $X$ is transitive, any member of $Y$ satisfying the same certificate would belong to $B$, contradicting that minimality. In either case, $Y$ carries the certificate and none of its members does.

Consider the structure on the actual members of $Y$ with the inherited membership relation. The certificate supplies a ZFC model $N$, and its inclusion into $W$ is full in the sense of \eqref{eq:full-membership}, because $Y$ is transitive in $W$. If a member of $N$ carried the certificate internally in $N$, the transport property would give a member of $Y$ carrying it in $W$, contrary to the choice of $Y$. Thus we have obtained a model of ZFC satisfying \eqref{eq:no-transitive-certificate}. Notice that this reasoning used Foundation only on an internally existing set; it did not appeal to external well-foundedness or to an externally least ordinal.

Pass to the constructible model of the model just obtained. The constructible model satisfies ZFC and $V=L$, and its inclusion is full. Consequently \eqref{eq:no-transitive-certificate} is preserved by the same certificate-transport argument. Finally, take a countable elementary substructure in the relational object language. Since \eqref{eq:no-transitive-certificate} and $V=L$ are sentences, they and every ZFC axiom are retained.

The constructible GCH and Jensen diamond theorems, together with regularity of the first two infinite successor cardinals, give the remaining assertions within the resulting model.
\end{proof}

These are precisely the ground inputs consumed by the iteration. We have not chosen an externally well-founded $\omega_2$ or performed a recursion through the external ordinal order of $M$. The iteration and its bookkeeping are internally existing sets of the object model.

\subsection{Preservation of the no-inner-measurable assertion}
\label{subsec:no-inner-measurable}

Call an injective map an \emph{inner-model embedding} if it is full as in \eqref{eq:full-membership} and its range contains every ordinal object of the target model. An inner measurable in a target ZFC model means a ZFC model equipped with such an embedding and with a measurable cardinal in its own internal sense. This semantics does not require either structure to be externally well-founded.

\begin{lemma}[Constructible images]\label{lem:constructible-images}
Suppose $j:U\to E$ is an inner-model embedding between ZF models. Then
\begin{equation}
 L^E(y)\quad\Longleftrightarrow\quad
 \exists x\,\bigl(L^U(x)\wedge j(x)=y\bigr).
 \label{eq:constructible-image}
\end{equation}
In particular, the constructible parts are membership-isomorphic by the induced map.
\end{lemma}

\begin{proof}
The set-coded Jensen hierarchy computation has a $\Sigma_1$ recursion certificate. This certificate transports along the full embedding, so the hierarchy value at a source ordinal maps to the hierarchy value at the corresponding target ordinal. Since all ordinal objects of the target are images, uniqueness of the hierarchy computation gives the reverse implication in \eqref{eq:constructible-image} as well. Fullness of the resulting map on the constructible structures follows from transitivity of the constructible part and \eqref{eq:full-membership}. This argument establishes equality of the actual constructible images and does not use external transfinite induction through the ordinals of an ill-founded model.
\end{proof}

Let $\Xi$ be the parameter-free first-order sentence that the constructible universe has no transitive set carrying the full internal ZFC model certificate:
\[
 \Xi:\qquad L\models\neg\exists X\,\operatorname{TM}(X).
\]
The use of this sufficient first-order assertion is convenient: a metatheoretic quantification over inner-model structures need not itself be treated as a single first-order sentence.

\begin{lemma}[Outer-model preservation]\label{lem:no-inner-measurable-preservation}
Let $M$ be the ground from Lemma~\ref{lem:consistency-ground}. Every actual set-generic extension $M[G]$ satisfies $\Xi$ and admits no inner model with a measurable cardinal.
\end{lemma}

\begin{proof}
The check-map embedding $i:M\to M[G]$ is full and contains all ordinal objects of its target in its range. These are properties of the actual forcing construction, not additional hypotheses on the chosen forcing. Lemma~\ref{lem:constructible-images} and $M\models V=L$ therefore identify $L^{M[G]}$ with the image of $M$. Were a transitive ZFC certificate present in $L^{M[G]}$, that certificate would transport to $M$ under the inverse constructible isomorphism, contradicting \eqref{eq:no-transitive-certificate}. Hence $M[G]\models\Xi$.

Suppose for contradiction that some inner ZFC model $U$ of $M[G]$ has a measurable cardinal $\kappa$. In $U$, measurability makes $\kappa$ uncountable, regular, and a strong limit. The same cardinal is inaccessible in $L^U$: a smaller cofinality or a failure of cardinality in $L^U$ would also be witnessed in $U$, and a strong-limit failure in $L^U$ would supply a $\kappa$-sized injection into a powerset of a smaller cardinal in $U$. Thus the rank segment $V_\kappa^{L^U}$ carries the full internal transitive ZFC certificate. The inaccessible-to-certificate theorem supplies this uniform satisfaction data; it does not merely assert that every externally standard ZFC axiom holds in the rank segment.

Apply Lemma~\ref{lem:constructible-images} to the embeddings $M\to M[G]$ and $U\to M[G]$. Their constructible images coincide. Consequently the constructible part of $U$ maps fully into the constructible ground $M$, and the transitive ZFC certificate just obtained in $L^U$ transports to $M$. This contradicts \eqref{eq:no-transitive-certificate}.
\end{proof}

The lemma applies to every set-generic extension of this particular ground. No preservation property specific to the weighted packet forcing is needed for the inner-model conclusion, and no consistency hypothesis resembling the existence of a countable transitive ZFC model is inserted.

\subsection{The literal fixed-source statement and relative consistency}
\label{subsec:negative-relative-consistency}

For the fixed dyadic grid $D$ and its summable ideal $\mathcal S_D$, denote by $\Phi_D$ the statement
\[
 \forall\mathcal A\;\bigl(\mathcal A\text{ is an infinite MAD family}
 \ \Longrightarrow\ \mathcal I(\mathcal A)\le_K\mathcal S_D\bigr).
\]
The statement is encoded uniformly in pure set theory. In its internal definition the row arity $k_i$ is the finite ordinal cardinal of the powerset of $i$. The arity function and its associated grid are actual sets. For a grid subset $Y$ and an internal finite cutoff $N$, the token set is
\[
 T_N(Y)=\{(i,a,B):i<N,\ (i,a)\in Y,\ B\subseteq\{j:i<j<N\}\}.
\]
The summable ideal condition is equivalently the existence of an internal finite cardinal $c$ such that $T_N(Y)$ injects into $c\times\mathcal P(N)$ for every internal finite cutoff $N$. In ordinary arithmetic this is exactly the uniform bound on the partial sums of $\sum_i |Y_i|2^{-(i+1)}$. This description needs no host-language summation over externally standard natural numbers. The equivalence with the row-bound budget used by the construction is verified using a single internal book of row injections, rather than an external list of finite maps. All preimages and reduction functions quantified in $\Phi_D$ are likewise actual object-model sets.

\begin{theorem}[Bare relative consistency of the negative model]\label{thm:negative-relative-consistency}
\[
 \operatorname{Con}(\mathrm{ZFC})\quad\Longrightarrow\quad
 \operatorname{Con}(\mathrm{ZFC}+\Phi_D+\Xi).
\]
The witness model satisfies the fixed dyadic reduction assertion for every infinite MAD family, has no inner model with a measurable cardinal, and satisfies the negative Laflamme, harmonic, physical density-zero,
trace-null and random-indestructibility conclusions proved above.
\end{theorem}

\begin{proof}
Assume ordinary syntactic consistency of ZFC. By Lemma~\ref{lem:consistency-ground}, take an actual countable constructible ground $M$ with CH and the diamond sequence on its internal $S^{\omega_2}_{\omega_1}$. The weighted iteration theorem supplies an actual set forcing $\mathbb P$ in $M$ and a generic filter $G$ over $M$, with $M[G]\models\Phi_D$. This invokes the theorem about the literal history-dependent iteration, not an assumption that a forcing with the desired properties exists. In particular the terminal assertion concerns every actual MAD-family element of the final model, using the arbitrary-name reflection and permanent local packet certificates.

The general forcing theorem gives $M[G]\models\mathrm{ZFC}$. Lemma~\ref{lem:no-inner-measurable-preservation} gives $M[G]\models\Xi$ and the absence of an inner measurable. Thus first-order soundness gives the displayed syntactic consistency conclusion. The same-model consequences established above follow directly from $\Phi_D$, without further forcing.
\end{proof}

\paragraph{Scope of the formal conclusion.}
The consistency hypothesis is exactly the syntactic consistency of ZFC, and the conclusion is witnessed by an actual object-language model, not a countable transitive model hypothesis. The sentence $\Xi$ is a sufficient first-order no-inner-measurable assertion. The fixed source $\mathcal S_D$ is one canonical tall summable ideal. The theorem as stated does not quantify over all tall analytic $P$-ideals or establish a universal simultaneous choice of source ideals.

\paragraph{Native verification.}
The ground construction is formalized in the consistency-ground
and constructible-image modules. The model-level theorem
\begin{quote}\small
\nolinkurl{exists_negative_mad_no_inner_measurable_model_of_consistency}
\end{quote}
consumes the actual iteration theorem and gives an actual
first-order structure from syntactic consistency. The corresponding
pure-syntax theorem closes the relative-consistency statement
above. The aggregate model declaration and its syntactic
consistency counterpart certify all the named consequences in one
model. The closure was independently replayed against the actual
iteration theorem; Section~\ref{sec:formalization} lists its exact
interfaces. The literal density-zero and harmonic presentations,
trace-null reduction, and genuine random-forcing order all have
separate checked native definitions.

\section{Formalization and scope of verification}\label{sec:formalization}

The source accompanying this manuscript is organized under the
\nolinkurl{Papers/Formalizations/} hierarchy of
\nolinkurl{InfinitaryCombinatorics}, using Lean~4.37.1 and the pinned
version of \texttt{YesMetaZFC}. The combined entry module is
\nolinkurl{Formalizations.MeetingMADSeriesFull}; the separate positive,
structural, ambient forcing and native consistency modules retain
their original scopes.

The formalization source is available in the public repository at
\href{https://github.com/EgoFakeFantasy/InfinitaryCombinatorics/tree/78727b12a30679e28900f92eaafa0d370d2252d2/Papers/Formalizations}{the
pinned source revision}.

For the positive part, the finite derivative collapse is entirely
combinatorial. Its formal statement does not assume CH or transfer
through a constructible inner model. The subsequent square source,
its positive diagonal, actual finite prefix lifts, and internally
countably directed receiver are proved on their concrete finite
tagged carriers. The actual meeting calendar and the native
Dodd--Jensen/weak-square input are established in separate modules.
In particular the declaration
\begin{quote}\small \nolinkurl{square_mad_of_no_inner_measurable}\end{quote}
has the native no-inner-measurable hypothesis, and the declaration
\begin{quote}\small \nolinkurl{one_mad_all_named_and_covered_of_no_inner_measurable}\end{quote}
establishes the simultaneous transfer, rather than a separate
family for each named ideal.

The negative result is formalized at the level of actual
first-order structures and forcing extensions. It is not obtained
by assuming a countable transitive model. Internal finite and
countable induction, the selective ultrafilter construction, the
weighted packet forcing, the actual generic branch and map, and
the history-indexed countable-support iteration all refer to the
model's own sets and natural numbers. In particular, the following
declarations close distinct stages of the proof:
\begin{itemize}[leftmargin=*]
\item \nolinkurl{packet_fixed_width_capture}: a genuine fixed-width
  localization theorem for the weighted native forcing;
\item \nolinkurl{native_packet_capture}: the corresponding full
  arbitrary-width capture after native block recoding;
\item \nolinkurl{native_packet_menu_poison} and
  \nolinkurl{packet_generic_old_actor_small}: the actual old-menu
  certificate and each old actor's fixed-source budget;
\item \nolinkurl{reflected_rich_factor_reduction}: composition of
  the immediate factor's genuine generic receipts with the
  full check-preserving embedding into the terminal extension;
\item \nolinkurl{weighted_history_final}: a single actual iteration
  whose generic extension satisfies the fixed-dyadic sentence for
  every infinite MAD;
\item \nolinkurl{no_laflamme_no_inner_measurable_consistency}:
  the final syntactic consistency theorem from
  \texttt{Consistent ZFC}.
\end{itemize}
The aggregate declaration
\nolinkurl{exists_named_negative_no_inner_measurable_model}
and its syntactic consistency counterpart establish that one and the
same actual structure satisfies the fixed-dyadic, harmonic,
density-zero, trace-null, no-random-indestructible and no-Laflamme
sentences, as well as the sufficient object-language no-measurable
sentence and the precise native no-inner-measurable predicate.

The checked source also includes explicit boundary results and the
ambient one-factor preservation analysis. The ambient general
summable-source results and the native fixed-dyadic global
consistency theorem should not be confused: the formal global
endpoint fixes the dyadic source and proves a single model
statement. This is already sufficient for the stated no-Laflamme
conclusion. Neither declaration is an assertion that the same
method gives a positive MAD theorem for arbitrary $F_\sigma$ ideals.

The endpoint axiom audits print only the standard Lean axioms
\texttt{propext}, \nolinkurl{Classical.choice}, and
\texttt{Quot.sound} (or subsets thereof). The integrated source overlay contains 418 Lean source files.
The verification records identify 422 successful source/entry
checks, including deliberately repeated checks of revised roots,
and 1052 successful printed axiom records (not 1052 distinct
statements). No full monolithic upstream Lake rebuild is claimed:
that separate reproducibility attempt encountered a memory limit;
every own source and the exact combined entry were checked with
pinned dependency objects. The source and verification
manifest accompanying this draft identify the exact pinned
dependencies, independently checked endpoints, and full versus
individual source replay results. The proof-producing native
modules do not introduce declarations using \texttt{sorry} or
additional axioms.

\section*{Acknowledgement of AI assistance}
OpenAI reasoning models were used extensively in developing
and checking the mathematical arguments, implementing the Lean
formalization, and drafting the exposition. Independent review of
individual proof modules also used AI assistance. The accompanying formal proof source and kernel
audit provide a separate record of the verified results.
\bibliographystyle{plain}
\bibliography{references}
\end{document}